\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,top=3cm,bottom=2.5cm,left=3cm,right=3cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,needspace}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=red,citecolor=red,urlcolor=red,pdfauthor={Buer Baji},pdftitle={Local structure of algebraic stacks and adequate moduli spaces}]{hyperref}
\usepackage{bookmark}
\setlist[enumerate,1]{label=\textup{(\alph*)},leftmargin=*,itemsep=2pt,beginpenalty=10000}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\W}{\mathcal W}
\newcommand{\Z}{\mathcal Z}
\newcommand{\G}{\mathcal G}
\newcommand{\I}{\mathcal I}
\newcommand{\A}{\mathbb A}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\ST}{\overline{\mathrm{ST}}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\ssm}{\mathrm{ss}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\F}{\mathcal F}
\newcommand{\OO}{\mathcal O}
\newcommand{\fm}{\mathfrak m}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\newcommand{\PP}{\mathbb P}
\newcommand{\MM}{\mathcal M}
\newcommand{\PPs}{\mathcal P}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Db}{\mathrm D^b}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\St}{\mathrm{St}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\Coh}{\operatorname{Coh}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cV}{\mathcal V}

\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\Filt}{\operatorname{Filt}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\cEnd}{\mathcal{E}nd}
\newcommand{\tagref}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{Tag #1}}

\title[Local structure of algebraic stacks]{Local structure of algebraic stacks\\ and adequate moduli spaces}
\author{Buer Baji}
\address{Qiuzheng College, Tsinhua University}
\email{buerbajimath@gmail.com}

\begin{document}

\begin{abstract}
Let $\X$ be a quasi-separated algebraic stack with affine stabilizers, locally of finite type over a Noetherian scheme.
We show that \'etale locally around a closed point with geometrically reductive stabilizer, $\X$ is a quotient of an affine scheme by a general linear group.
We also prove coherent completeness for affine quotients by smooth affine geometrically reductive group schemes over complete Noetherian local rings.

We give a valuative criterion for the existence of separated and proper adequate moduli spaces in arbitrary characteristic.
As a first application, we prove properness of the Hitchin morphism for semistable bundles with commuting twisted endomorphisms and of its analogue for twisted quiver bundles.
We construct proper adequate moduli spaces of Bridgeland semistable objects on projective schemes and prove finiteness of the forgetful morphism for linearized objects.
We also prove semistable reduction for weak $\Theta$-stratifications and apply it to parahoric torsors.
\end{abstract}
\maketitle
\vspace{-1em}
\linespread{1.16}\selectfont

\section{Introduction}

\subsection{Local structure of algebraic stacks}
Let $G$ be a reductive group acting on an affine variety $U$ over an algebraically closed field of characteristic zero.
Luna's \'etale slice theorem describes the action near a closed orbit in terms of the action of the stabilizer on a slice.
For algebraic stacks, Alper, Hall and Rydh proved an \'etale local structure theorem around points with linearly reductive stabilizers \cite{Luna,AHR}.

In positive characteristic, this assumption already excludes the stabilizer $\GL_2$ of a direct sum of two copies of a simple object.
In particular, it is too restrictive for the study of moduli spaces of semistable objects.
In this paper we prove the following conjecture of Alper and Halpern-Leistner \cite[Conjecture~6.15]{AH}.

\begin{theorem}\label{thm:local}
Let $\X$ be a quasi-separated algebraic stack with affine stabilizers, locally of finite type over a Noetherian scheme $S$.
Let $x\in|\X|$ be a closed point with geometrically reductive stabilizer.
Then there exist a pointed \'etale morphism
\[
                f\colon \big([\Spec A/\GL_m],w\big)\longrightarrow(\X,x)
\]
and an isomorphism $\G_w\xrightarrow{\sim}\G_x$ of residual gerbes induced by $f$, where $w$ is closed.
Moreover, $f$ can be chosen representable if $\X$ has separated diagonal, and affine if $\X$ has affine diagonal.
\end{theorem}

The assertion about affineness uses the absolute diagonal of $\X$.
Here and in the following we check geometric reductivity at a geometric representative of the point.
The integer $m$ in our construction depends on the infinitesimal neighborhoods of $\G_x$ in $\X$.
The chart retains the stabilizer through the isomorphism of gerbes even though its presentation uses a general linear group.

The same argument gives the following result on coherent completeness, cf.\ \cite[Conjecture~1.1]{AHL}.

\begin{theorem}\label{thm:complete}
Let $(R,\fm)$ be a complete Noetherian local ring and $G$ a smooth affine geometrically reductive group scheme over $R$ acting on an affine scheme $\Spec A$ of finite type over $R$.
Assume that $A^G=R$.
Let $\X=[\Spec A/G]$ and let $\X_n$ be the $n$-th infinitesimal neighborhood of the residual gerbe of its unique closed point.
Then $\X$ is cohomologically proper over $R$, the pair $(\X,\X_0)$ satisfies formal functions, and restriction induces an equivalence
\[
                     \Coh(\X)\xrightarrow{\sim}\varprojlim_n\Coh(\X_n).
\]
\end{theorem}

Alper, Hall and Lim proved Theorem~\ref{thm:complete} when $R$ is Artinian or $A=R$.
They also proved the theorem on formal functions in this setting \cite{AHL}.
We use their results on formal functions and on classifying stacks.

\subsection{Existence of adequate moduli spaces}
Over a field of characteristic zero, Alper, Halpern-Leistner and Heinloth characterized the existence of separated good moduli spaces in terms of $\Theta$-reductivity and S-completeness \cite[Theorem~A]{AHLH}.
In arbitrary characteristic they proved an analogous result for adequate moduli spaces under the additional assumptions of local reductivity and affine diagonal \cite[Theorem~5.4]{AHLH}.
Applying Theorem~\ref{thm:local}, we obtain the following result.

\begin{theorem}\label{thm:criterion}
Let $S$ be a Noetherian scheme and let $\X$ be a quasi-separated algebraic stack of finite type over $S$ with affine stabilizers and separated diagonal. Then the following are equivalent.
\begin{enumerate}
\item There exists an adequate moduli space $\X\to M$ with $M$ separated over $S$.
\item The morphism $\X\to S$ is $\Theta$-reductive and S-complete.
\end{enumerate}
Here the diagonal is taken over $S$. In this case, $M$ is proper over $S$ if and only if $\X\to S$ satisfies the existence part of the valuative criterion for properness.

If $S$ is excellent, it suffices to check valuative existence for discrete valuation rings essentially of finite type over $S$.
If moreover $\X$ has affine diagonal, it suffices to check \textup{(b)} for the same class of discrete valuation rings.
\end{theorem}

In particular, over a field one can test all three conditions on essentially finite type traits when the diagonal is affine.

\subsection{The Hitchin morphism}
Our first application of Theorem~\ref{thm:criterion} concerns the Hitchin morphism in arbitrary characteristic.
Let $C$ be a smooth projective geometrically connected curve over a field $k$.
Fix integers $r>0$, $d$ and line bundles $L_1,\ldots,L_q$ on $C$, where $q\ge1$.
Let $\cH^{\ssm}$ be the stack of tuples
\[
       (E,\theta_1,\ldots,\theta_q),\qquad
       \theta_i\colon E\longrightarrow E\otimes L_i,
\]
where $E$ is a vector bundle of rank $r$ and degree $d$, and the $\theta_i$ commute pairwise.
We require that on every geometric fiber
\[
             \frac{\deg F}{\rk F}\le \frac{d}{r}
\]
for every nonzero subsheaf $F\subset E$ such that $\theta_i(F)\subset F\otimes L_i$ for all $i$.

\begin{corollary}\label{cor:intro-hitchin}
The stack $\cH^{\ssm}$ admits an adequate moduli space $\cH^{\ssm}\to M$.
The coefficients of the individual characteristic polynomials induce a proper morphism
\[
              h\colon M\longrightarrow
              \bigoplus_{i=1}^q\bigoplus_{j=1}^r H^0(C,L_i^{\otimes j}).
\]
\end{corollary}

For $q=1$ and $L_1=\omega_C$ this is the usual Hitchin morphism for $\GL_r$.
The proof of Corollary~\ref{thm:higgs} uses the monic equations given by the characteristic polynomials to extend the tuple over a trait, followed by semistable reduction.

If the endomorphisms do not commute, the individual characteristic polynomials no longer suffice.
For instance, on $\OO_C^{\oplus2}$ the endomorphisms $e_{12}$ and $z e_{21}$ both have characteristic polynomial $T^2$, whereas the trace of their product is $z$.
This leads us to consider all simultaneous conjugation invariants.

More generally, let $Q$ be a finite quiver, possibly with oriented cycles.
Fix ranks and degrees at its vertices and a line bundle $L_a$ for each arrow $a$.
A twisted quiver bundle consists of vector bundles $E_i$ and morphisms
\[
                  \theta_a\colon E_{s(a)}\longrightarrow E_{t(a)}\otimes L_a .
\]
Choose multihomogeneous generators $f_1,\ldots,f_m$ of the invariant ring of the representation space of $Q$ of the given ranks under change of bases.
Write $\beta_{ja}$ for the degree of $f_j$ in the arrow $a$.

\begin{corollary}\label{cor:intro-quiver}
For every rational stability parameter $\alpha$, the stack of $\alpha$-semistable twisted quiver bundles admits an adequate moduli space $M_{Q,\alpha}$.
The morphism
\[
    M_{Q,\alpha}\longrightarrow
       \bigoplus_{j=1}^m H^0\Big(C,\bigotimes_{a\in Q_1} L_a^{\otimes\beta_{ja}}\Big),
       \qquad (E_i,\theta_a)\longmapsto (f_j(\theta))_j
\]
is proper. In particular, if $Q$ has no oriented cycles, $M_{Q,\alpha}$ is proper over $k$.
\end{corollary}

We refer to Section~\ref{sec:quiver} for the definition of $\alpha$-semistability and the proof of Theorem~\ref{thm:quiver}.
The key observation is that the matrices of paths between two fixed vertices generate a finite module over the invariant ring.
A finite collection of paths thus suffices to construct lattices preserved by all arrows.
For the quiver $1\to2$ we obtain proper adequate moduli spaces of semistable triples, including for parameters on walls.

\subsection{Bridgeland semistable objects}
Let $X$ be a projective scheme over a field $k$.
We write $\Db(X)$ for the bounded derived category of coherent sheaves on $X$.
We use stability conditions over $\Spec k$ in the sense of \cite[Definition~21.15]{BL}, with the conventions of \cite[Definition~8.17]{LLL}.
In particular, openness and boundedness in families are part of the hypotheses.

\begin{corollary}\label{thm:brid}
Let $\sigma=(Z,\PPs)$ be a stability condition over $\Spec k$ on $\Db(X)$ with class map to a lattice $\Lambda$.
Let $v\in\Lambda$ and $\phi\in\mathbb R$ satisfy $Z(v)\in\mathbb R_{>0}e^{i\pi\phi}$.
Then the stack
\[
                 \MM_\sigma(v,\phi)
\]
of $\sigma$-semistable objects of class $v$ and phase $\phi$ admits a proper adequate moduli space over $k$.
\end{corollary}

In particular, by \cite[Theorems~1.1 and 10.3]{LLL}, for any projective scheme over any field there exist stability conditions with this property.
Smoothness and reducedness of $X$ are unnecessary.
We prove a relative version for semiorthogonal components in Theorem~\ref{thm:relative}.
This extends the moduli space statement of \cite[Theorem~21.24(3)]{BL} to arbitrary characteristic with adequate moduli spaces.

\subsection{Equivariant objects and nilpotent endomorphisms}
In the setting of Corollary~\ref{thm:brid}, write $M_\sigma(v,\phi)$ for the adequate moduli space.
Let $\Gamma$ be a finite group acting on $X$ such that pullback preserves the slicing and the class $v$ after every field extension.
Let $B$ be a finite dimensional associative unital $k$-algebra.

\begin{corollary}\label{cor:intro-equivariant}
The stack of objects of $\MM_\sigma(v,\phi)$ equipped with a $\Gamma$-linearization and a commuting left $B$-action has a proper adequate moduli space.
Forgetting both actions induces a finite morphism
\[
                M_\sigma^{\Gamma,B}(v,\phi)\longrightarrow M_\sigma(v,\phi).
\]
\end{corollary}

Theorem~\ref{thm:actions} gives the relative statement.
In particular, taking $B=k$ gives finiteness for linearized objects even when $\operatorname{char}k$ divides $|\Gamma|$.
Taking $\Gamma=\{1\}$ and $B=k[t]/(t^m)$, we obtain the adequate moduli space $N_m$ of pairs $(E,u)$ with $u\in\End(E)$ and $u^m=0$.
For every $m\ge1$, the zero section induces an isomorphism
\[
                 M_\sigma(v,\phi)_{\red}\xrightarrow{\sim}(N_m)_{\red}
\]
by Corollary~\ref{cor:nilpotent}.
Indeed, $u$ acts trivially on the associated graded object of the filtration by the kernels of its powers.

\subsection{Semistable reduction}
In Theorem~\ref{thm:modification} we extend the elementary modification theorem of \cite[Theorem~6.3]{AHLH} to weak $\Theta$-strata.
This allows the evaluation morphism of a stratum to be finite and radicial, a condition which arises naturally in positive characteristic.
We deduce semistable reduction for well-ordered weak $\Theta$-stratifications.
Applications include moduli spaces of objects in abelian categories and proper adequate moduli spaces of semistable parahoric torsors in a fixed component under the hypotheses of Corollaries~\ref{thm:abelian} and~\ref{thm:parahoric}, respectively.

\subsection{Related work}\label{sec:related}

\emph{\'Etale slices and coherent completeness.}
There is a distinction in positive characteristic between a slice for a given group action and the quotient presentation in Theorem~\ref{thm:local}.
Let $G$ be a reductive group over an algebraically closed field of positive characteristic acting linearly on a finite-dimensional vector space $V$, and let $x\in V$ have closed separable orbit.
By Bardsley and Richardson \cite[Proposition~7.4]{BR}, an \'etale slice at $x$ exists if and only if
\[
                         V=T_x(G\cdot x)\oplus W
\]
for a $G_x$-stable subspace $W$.
Theorem~\ref{thm:local} allows us to change the presenting group while preserving the residual gerbe.
In particular, its application to $[V/G]$ does not require such a splitting.

For good moduli spaces over a complete Noetherian local ring, Geraschenko and Zureick-Brown \cite[Theorem~1.1]{GZB} proved formal GAGA along the closed fiber under the resolution property.
Completion along the residual gerbe, as in \cite{Luna,AHR,AHL}, can involve a strictly smaller substack.
For instance, for the scaling action on $\A^1_k$, the closed fiber of $[\A^1_k/\Gm]\to\Spec k$ is the whole stack, whereas the closed gerbe is $B\Gm$.
In the adequate setting, \cite[Corollary~4.9]{AHL} gives formal functions for general linear quotients.
To algebraize a formal coherent sheaf we also need to lift its generators and relations.
The vanishing result of van der Kallen \cite[Proposition~1.4]{vdK} applies to algebras with a good Grosshans filtration.
Using \cite[Theorems~29 and 30]{FvdK}, we obtain the uniform vanishing of Theorem~\ref{thm:vanishing} for arbitrary finitely generated rational $\GL_d$-algebras over a field of positive characteristic.

\smallskip
\noindent\emph{Adequate moduli spaces.}
Alper \cite{Alp} introduced adequate moduli spaces to treat quotients by geometrically reductive groups.
The local reductivity hypothesis in \cite[Theorem~5.4]{AHLH} concerns the existence of quotient charts.
Under the assumptions of Theorem~\ref{thm:criterion}, S-completeness gives geometric reductivity of the stabilizers at closed points, and Theorem~\ref{thm:local} supplies the charts.
For a separated diagonal, we apply the affine diagonal case of \cite[Theorem~5.4]{AHLH} to the fiber products of the charts over $\X$ and descend the resulting adequate moduli spaces.

\smallskip
\noindent\emph{Hitchin morphisms and bundles on curves.}
For a single twisted endomorphism the relevant constructions go back to Hitchin \cite{Hit} and Nitsure \cite{Nit}.
For representations of quivers by sheaves on complex projective manifolds, Schmitt \cite{SchQ} constructed a quasi-projective moduli space and a projective generalized Hitchin morphism.
Our argument for Theorem~\ref{thm:quiver} works over an arbitrary field on a smooth projective curve.
It produces an adequate moduli space and proves properness over the invariant base by extending the arrow maps simultaneously.

For Higgs bundles with reductive structure group, \cite[Corollary~6.21]{AHLH} proves valuative existence for the Hitchin morphism under restrictions on the characteristic.
Fern\'andez Herrero and Zhang \cite[Theorem~1]{FHZ} constructed quasi-projective adequate moduli spaces of semistable meromorphic $t$-connections under a low height hypothesis.
Corollary~\ref{cor:intro-hitchin} concerns $\GL_r$ and allows several commuting operators with arbitrary line bundle twists.
For parahoric torsors, Balaji and Seshadri \cite{BS} constructed moduli spaces over $\mathbb C$.
We use Heinloth's numerical criterion \cite{Hei} and the canonical reductions of \cite[Section~8]{AHLH}.
Theorem~\ref{thm:modification} allows us to use the resulting weak strata directly.

\smallskip
\noindent\emph{Bridgeland moduli spaces.}
The construction of stability conditions on projective families is due to Li, Liu, Liu, Macr\`i, Perry, Stellari and Zhao \cite{LLL}.
For the moduli problem, Bayer, Lahoz, Macr\`i, Nuer, Perry and Stellari \cite[Lemma~21.22]{BL} prove semistable reduction over essentially finite type traits.
Our use of Theorem~\ref{thm:criterion} requires two further extension results, for a filtration of the generic fiber and for an isomorphism between two generic fibers.
We prove both in the relative heart in Section~\ref{sec:bridgeland}.

For a smooth good moduli space of stable objects over $\mathbb C$, Beckmann and Oberdieck \cite[Theorem~1.2]{BO} describe the forgetful morphism over the linearizable components of the fixed locus as a torsor under the character group.
When $\Gamma$ acts on $X$, Theorem~\ref{thm:actions} gives finiteness for semistable objects in arbitrary characteristic and allows a commuting action of a finite-dimensional algebra.

\subsection{Idea of the proof}
Let $\I$ be the ideal of $\G_x$ and let $\cV$ be a faithful vector bundle on $\G_x$. The obstruction groups for lifting $\cV$ to all infinitesimal neighborhoods are
\[
 H^2\big(\G_x,\cEnd(\cV)\otimes\I^j/\I^{j+1}\big),\qquad j\ge1.
\]
In positive residue characteristic, following the suggestion in \cite[Section~6.8]{AH}, we use Steinberg representations.
The main point is to find \emph{one} faithful bundle for which all these groups vanish.

More precisely, let $G=\GL_d$ over a field of characteristic $p>0$ and let $\St_r$ be the $r$-th Steinberg representation.
For a finite equivariant module $M$ over a finitely generated $G$-algebra, we prove that
\[
              H^i(G,M\otimes\End(\St_r))=0,\qquad i>0,\quad r\gg0.
\]
The module $M$ can be infinite dimensional over the ground field.
We reduce to a theorem of van der Kallen by passing to the Grosshans graded algebra, taking a Frobenius power of its good filtration hull and computing the cohomology of the Frobenius kernel.
Applying this to a finite module over $\gr_\I\OO_\X$ gives the required simultaneous vanishing.

We use the same result in degree one to lift equivariant generators.
For this we replace a space of generators $U$ by $U\otimes\End(\St_r)$ and use the trace to map it onto $U$.
Applying this construction to both generators and relations proves Theorem~\ref{thm:complete} for general linear groups.
We then embed the system of frame bundles into a single representation over the base.
Coherent completeness, Tannaka duality and equivariant Artin algebraization give Theorem~\ref{thm:local}.

\subsection{Notation}
We write $\G_x$ for the residual gerbe at $x$ and $\kappa(x)$ for its residue field.
For a closed immersion $\X_0\subset\X$ defined by $\I$, we put $\X_n=V(\I^{n+1})$.
The pair $(\X,\X_0)$ is \emph{coherently complete} if the restriction functor in Theorem~\ref{thm:complete} is an equivalence.
A stack is \emph{fundamental} if it admits an affine morphism to $B\GL_m$ for some $m$, or equivalently if it is of the form $[\Spec A/\GL_m]$.
A trait is the spectrum of a discrete valuation ring, abbreviated to DVR.

\subsection{AI disclosure}
OpenAI's ChatGPT and Codex were used in developing the arguments, checking references and preparing the manuscript.
\section{Uniform cohomology vanishing}\label{sec:steinberg}
Let $k$ be a field of characteristic $p>0$. For $G=\SL_d$ let
\[
  \St_r=L((p^r-1)\rho),\qquad D_r=\End_k(\St_r),
\]
where $\rho$ is the half sum of the positive roots.
For $\GL_d$ take the extension with highest weight $(p^r-1)(d-1,d-2,\dots,0)$.
We take $\St_0=k$ and use the trivial module in rank one.
Cohomology means rational cohomology, equivalently cohomology on the classifying stack.

\begin{theorem}\label{thm:vanishing}
Let $G=\SL_d$ or $\GL_d$. Let $A$ be a finitely generated commutative rational $G$-algebra over $k$ and $M$ a finite $A$-module with compatible rational action. Then for some $r_0=r_0(A,M)$,
\begin{equation}\label{eq:van}
           H^i(G,M\otimes_k D_r)=0
                   \quad\text{for every }i>0,\quad r\ge r_0.
\end{equation}
If $M=\bigoplus_j M_j$ equivariantly, one and the same $r_0$ works for all the $M_j$.
\end{theorem}
\begin{proof}
Rational cohomology commutes with field extension and filtered colimits, as can be seen from the rational cochain complex with terms $M\otimes k[G]^{\otimes n}$.
We may assume $k$ algebraically closed.
It suffices to prove the assertion for $\SL_d$ since $\GL_d/\SL_d$ is a torus.

\smallskip
\noindent\emph{The good filtration case.}
Suppose $A$ has a good filtration. By \cite[Proposition~1.4]{vdK} we have
\[
 H^1(G,M\otimes D_s\otimes k[G/U])=0 \qquad(s\gg0)
\]
for a maximal unipotent $U$.
In that proposition the module denoted by $\St_t$ is $\nabla(t\rho)$.
Take $t=p^s-1$ and use the self-duality of the Steinberg module on $\SL_d$.
By \cite[Proposition~28]{FvdK} this gives vanishing in every positive degree with the same tensor factor $k[G/U]$.
The trivial representation is a direct summand of $k[G/U]=\bigoplus_{\lambda\text{ dominant}}\nabla(\lambda)$, giving \eqref{eq:van} in this case.

\smallskip
\noindent\emph{The Grosshans graded algebra.}
Fix a maximal torus $T$ and opposite Borel subgroups $B^+$ and $B^-$, with $U$ the unipotent radical of $B^+$.
For a rational module $V$, let $V_{\le j}$ be the largest $G$-submodule all of whose weights $\lambda$ satisfy
\[
                 \sum_{\alpha>0}\langle\lambda,\alpha^\vee\rangle\le j.
\]
This is the increasing Grosshans filtration.
It is exhaustive by local finiteness, and $V_{\le -1}=0$ since every nonzero finite dimensional module has a dominant weight.
It is compatible with tensor products and direct sums.
Put
\[
  B=\gr A,\qquad P=\gr M,\qquad
 C=\operatorname{hull}_{\nabla}(B)=\operatorname{ind}_{B^-}^G(A^U).
\]
Here $B^-$ acts on $A^U$ via $T$. In particular,
\[
               C=\bigoplus_{\lambda\ {\rm dominant}}
                      \nabla(\lambda)\otimes_k (A^U)_\lambda
\]
as a $G$-module, with trivial action on the multiplicity spaces.
By \cite[Theorems~29 and 30]{FvdK}, $B$ and $C$ are finitely generated and $B\hookrightarrow C$ is power surjective.
Applying finite generation to $A\ltimes M$ gives finite generation of the square-zero extension $B\ltimes P$, so $P$ is finite over $B$.

There is a \emph{single} $e$ such that $c^{p^e}\in B$ for every $c\in C$.
Indeed, apply power surjectivity also to $A[z]$ with $z$ invariant.
Both the filtration and the hull commute with adjoining $z$.
If $(z+c)^n\in B[z]$ and $n=p^a u$ with $p\nmid u$, the coefficient of $z^{n-p^a}$ is $u c^{p^a}$.
Now take the maximum over finitely many algebra generators of $C$.
See also \cite[Proposition~41]{FvdK} and \cite[Lemma~2.3 and Section~3]{vdKG}.
Consequently the map
\[
              C^{(e)}\longrightarrow B,\qquad c\otimes b\longmapsto b c^{p^e}
\]
is finite.
Indeed every generator of $B$ has its $p^e$-th power in the image.
Here the superscript denotes scalar twist.
The map is $G$-equivariant via the relative Frobenius $F^e\colon G\to G^{(e)}$.
This argument allows nilpotents.

\smallskip
\noindent\emph{The Frobenius kernel.}
Write $G_e=\ker F^e$. The module
\[
                 N=(P\otimes D_e)^{G_e}
\]
is finite over $C^{(e)}$.
Indeed $G_e$ acts trivially on this Noetherian ring and $P\otimes D_e$ is a finite module over it.
The action on $N$ by $G^{(e)}$ is compatible with that on $C^{(e)}$.
This last algebra has a good filtration for $G^{(e)}$.

The Steinberg tensor product theorem and injectivity of $\St_e$ over $G_e$ give
\[
 D_{e+s}\simeq D_e\otimes (F^e)^*D_s(G^{(e)}),
 \qquad H^j(G_e,P\otimes D_{e+s})=0\quad(j>0).
\]
See \cite[II.3.17--18 and II.10.2]{Jan}.
Tensoring an injective with a finite-dimensional representation preserves injectivity, by the exact adjoint given by its dual.
Arbitrary $P$ is treated by filtered union.
The Lyndon--Hochschild--Serre spectral sequence therefore gives
\begin{equation}\label{eq:lhs}
 H^i(G,P\otimes D_{e+s})
  \simeq H^i\big(G^{(e)},N\otimes D_s(G^{(e)})\big).
\end{equation}
By the good filtration case applied to $C^{(e)}$ and $N$, this vanishes for all $i>0$ and all sufficiently large $s$.

\smallskip
\noindent\emph{Passage from $\gr M$ to $M$.}
Every graded piece of $P$ is a $G$-direct summand of $P$.
Therefore the same bound works for the successive quotients of the Grosshans filtration of $M$.
Induct on the filtration degree using the long exact sequence, then take the filtered union.
This proves \eqref{eq:van}.
\end{proof}

\begin{corollary}\label{cor:gerbe}
Let $a\colon \G\to B_k\GL_d$ be an affine morphism of finite type, $\mathcal B$ a finite type quasi-coherent algebra on $\G$, and $\mathcal N$ a finite $\mathcal B$-module. Then for $r\gg0$,
\[
         H^i(\G,\mathcal N\otimes a^*D_r)=0\qquad (i>0).
\]
\end{corollary}
\begin{proof}
The algebra $a_*\mathcal B$ is of finite type and $a_*\mathcal N$ is finite over it, as is checked after pulling back to the standard atlas of $B_k\GL_d$.
Apply Theorem~\ref{thm:vanishing} to these objects, using exactness of affine pushforward and the projection formula.
\end{proof}

\section{Equivariant presentations and coherent completeness}\label{sec:complete}

Let $(R,\mathfrak m,k)$ be a Noetherian local ring and $L=\GL_{m,R}$.
We make no assumption on the characteristic of $R$.
In positive residue characteristic let $T_r$ be the finite free $L$-module obtained from the integral Weyl module of highest weight $(p^r-1)(m-1,\ldots,0)$, so $T_r\otimes k=\St_r$ by the Steinberg theorem.
Put $\widetilde D_r=\End_R(T_r)$.
When $\operatorname{char}k=0$, use $T_r=R$ and exactness of invariants on representations over $k$.

In what follows, representations need not be finitely generated over $R$. The adjective finite free always refers to the underlying $R$-module.

\begin{lemma}\label{lem:generators}
For an $L$-module $M$ and any finite set of its elements there is an equivariant map from a finite free $R$-representation to $M$ whose image contains those elements.
\end{lemma}
\begin{proof}
Write $R[L]=R[x_{ij},\det^{-1}]$. Each finite set of matrix coefficients is contained in a finite free subcoalgebra
\[
             D=\det^{-b}R[x_{ij}]_{\le d}
\]
for $b,d$ large enough, by the comultiplication formula for the matrix entries.
Its inclusion remains injective after tensoring with any $R$-module.
Indeed multiplication by the determinant is injective on polynomials with coefficients in that module by its unit leading coefficient.
For $v\in M$ whose coaction belongs to $M\otimes D$, evaluation on the second factor yields a map $D^\vee\to M$.
Give $D^\vee$ its regular left $D^\vee$-module structure, viewed as a right $D$-comodule.
Coassociativity gives equivariance, and the counit maps to $v$.
Take a sum of these maps.
\end{proof}

\begin{lemma}[Lifting after taking the trace]\label{lem:lift}
Suppose $\cdots\twoheadrightarrow M_{n+1}\twoheadrightarrow M_n\twoheadrightarrow\cdots$ is a system of $L$-modules, starting at $n=a$.
Let $K_n=\ker(M_{n+1}\to M_n)$ be killed by $\mathfrak m$.
Suppose the direct sum $\bigoplus_{n\ge a}K_n$ is finite over a finitely generated rational $L_k$-algebra with compatible action.
For a finite free $R$-representation $U$ and an equivariant map $f\colon U\to M_a$, the composite
\[
         U\otimes_R\widetilde D_r
         \xrightarrow{1\otimes\Tr} U\xrightarrow{f} M_a
\]
lifts to compatible equivariant maps to every $M_n$ for $r$ sufficiently large. Its image in $M_a$ equals that of $f$.
\end{lemma}
\begin{proof}
Given a lift to $M_n$, choose an $R$-linear lift to $M_{n+1}$. The difference between its translate and itself is a rational one-cocycle with values in
\[
             K_n\otimes_k U_k^\vee\otimes_k D_r^\vee .
\]
Here and below $D_r=k$ for residue characteristic zero.
Indeed the defect takes values in $K_n$ after tensoring with the flat coordinate algebra $R[L]$.
Since $\mathfrak m K_n=0$, the cochains in question are exactly those for $L_k$.
A coboundary corrects the lift to an equivariant map.
The trace pairing identifies $D_r^\vee$ with $D_r$.
Theorem~\ref{thm:vanishing} applied to $(\bigoplus K_n)\otimes U_k^\vee$ gives vanishing of these $H^1$ groups simultaneously.
Induct from $a$.
The ordinary trace is surjective since a diagonal matrix unit has trace one.
No invariant section of the trace is required.
\end{proof}

\begin{proposition}[Coherent completeness for general linear quotients]\label{prop:cc}
Let $(R,\mathfrak m,k)$ be complete Noetherian local. Let $L=\GL_{m,R}$ act on a finite type $R$-algebra $D$ such that $D^L=R$. Let $I\subset D$ be a stable ideal with $I\cap R=\mathfrak m$. Set
\[
       \mathcal H=[\Spec D/L],\qquad
       \mathcal H_n=[\Spec(D/I^{n+1})/L].
\]
Then restriction induces an equivalence
\[
          \Coh(\mathcal H)\ \xrightarrow{\ \sim\ }\
                                \varprojlim_n\Coh(\mathcal H_n).
\]
\end{proposition}
\begin{proof}
\smallskip
\noindent\emph{Full faithfulness.}
For any equivariant finite $D$-module $M$ and finite free $R$-representation $U$, formal functions \cite[Theorem~4.6(2) and Corollary~4.9]{AHL} applied to $M\otimes U^\vee$ gives
\[
 \Hom_{D,L}(D\otimes U,M)
  \xrightarrow{\sim}
   \varprojlim_n\Hom_{D/I^{n+1},L}
       ((D/I^{n+1})\otimes U,M/I^{n+1}M).
\]
In this application $I^L=\mathfrak m$ and $D^L=R$ is complete.
By Lemma~\ref{lem:generators} every finite equivariant $D$-module has a presentation by two such free modules.
Presentations remain right exact modulo $I^{n+1}$.
Taking kernels proves full faithfulness for every source.

\smallskip
\noindent\emph{Algebraization of a formal module.}
A compatible system $M_n$ gives, on forgetting equivariance, a finite module $\widehat M$ over the Noetherian $I$-adic completion $\widehat D$, with $\widehat M/I^{n+1}\widehat M=M_n$.
Here compatibility means that $M_{n+1}/I^{n+1}M_{n+1}\simeq M_n$, see \cite[\tagref{09B8}]{Stacks}.
The graded module
\[
                 \gr_I\widehat M=\bigoplus_{j\ge0} I^j\widehat M/I^{j+1}\widehat M
\]
is finite over $\gr_I D$, a finitely generated $k$-algebra since $D/I$ is of finite type over $k$ and $I/I^2$ is finite over $D/I$.
The action on each graded piece comes from a finite level.
The positive-degree part is a finite graded submodule by Noetherianity.

Choose $U\to M_0$ with image containing $D/I$-module generators by Lemma~\ref{lem:generators}. Apply Lemma~\ref{lem:lift} to obtain a compatible map
\[
             \widehat F=\widehat D\otimes_R(U\otimes_R\widetilde D_r)
                       \twoheadrightarrow\widehat M .
\]
Surjectivity follows by Nakayama since $I\widehat D$ lies in the Jacobson radical. Write $K=\ker(\widehat F\to\widehat M)$.

\smallskip
\noindent\emph{Relations.}
The kernels at finite levels are
\[
              K_n=K/(K\cap I^{n+1}\widehat F).
\]
Their system need not be the system of reductions of $K$ term by term. For each fixed $j\ge1$, Artin--Rees gives $K\cap I^{n+1}\widehat F\subset I^jK$ for all $n$ sufficiently large. Hence
\[
                    K/I^jK=K_n/I^jK_n \qquad(n\gg j)
\]
canonically.
This supplies compatible rational equivariant structures on the reductions of $K$, with equivariant maps to the reductions of $\widehat F$.
Applying the same argument to $K$ gives a presentation by finite free representations $V_1,V_0$ of the form
\[
      \widehat D\otimes_R V_1\xrightarrow{\widehat u}
      \widehat D\otimes_R V_0\longrightarrow\widehat M\longrightarrow0,
\]
where $\widehat u$ is equivariant modulo every power of $I$. By full faithfulness there exists a unique equivariant map
$u\colon D\otimes_R V_1\to D\otimes_R V_0$ inducing these reductions. The cokernel of $u$ has the prescribed restrictions.
\end{proof}

\begin{remark}
The inverse limit $\widehat M$ need not carry a rational $L$-action.
In the construction of the second set of generators we only use rational actions on $K/I^jK$.
This is the reason for applying Artin--Rees to the kernel of the completed presentation.
\end{remark}
\section{The local structure theorem}\label{sec:local}
\subsection{Lifting a faithful vector bundle}
Let $(R_0,\fm_0,k)$ be a Noetherian local ring.
Let $\X$ be a quasi-separated algebraic stack of finite type over $\Spec R_0$ with affine stabilizers.
Let $x$ be a closed point lying over the closed point of $\Spec R_0$ with geometrically reductive stabilizer.
Write
\[
       \G=\G_x,\qquad \I=\I_{\G/\X},\qquad \X_n=V(\I^{n+1}).
\]
The field extension $\kappa=\kappa(x)$ of $k$ is finite by \cite[Remark~5.7]{AHR}.

\begin{lemma}\label{lem:faithful}
There exist an integer $m>0$ and a compatible system of vector bundles $\cE_n$ of rank $m$ on $\X_n$ such that the frame bundles $P_n=\Fr(\cE_n)$ are affine schemes.
\end{lemma}
\begin{proof}
Choose a faithful vector bundle $\cV$ of rank $d$ on $\G$.
Indeed, take a finite extension $l/\kappa$ over which the gerbe has an object, by taking a closed point of a finite type atlas.
On $\G_l$ take a faithful representation of the affine stabilizer.
Its direct image on $\G$ is a vector bundle since $\G_l\to\G$ is finite locally free.
After pullback the counit surjects onto the original bundle, so faithfulness descends.

The associated map $a\colon \G\to B_k\GL_d$ is affine of finite type.
Indeed the frame space, viewed first over $\kappa$, becomes a homogeneous space $\GL_d/H$ over $l$, where $H$ is the stabilizer.
It is affine by geometric reductivity and \cite[Theorem~9.4.1]{Alp}.
Use faithfully flat descent and finiteness of $\kappa/k$.

The $\OO_\G$-algebra
\[
        \cB=\bigoplus_{j\ge0}\I^j/\I^{j+1}
\]
is of finite type since it is generated by the coherent module $\I/\I^2$. For $\operatorname{char}k=p>0$, apply Corollary~\ref{cor:gerbe} to
$\mathcal N=\cB\otimes\cEnd(\OO_\G\oplus\cV)$. Choose $r$ sufficiently large and put
\[
               \cE_0=(\OO_\G\oplus\cV)\otimes a^*\St_r.
\]
In residue characteristic zero omit the Steinberg factor, using the exactness of invariants for $\GL_d$ and affineness of $a$.
The bundle $\cE_0$ is faithful.
An automorphism acting trivially acts trivially first on the summand $a^*\St_r$ and then on $\cV$.
This argument works over test rings.
Moreover
\begin{equation}\label{eq:obs}
 H^2(\G,\cEnd(\cE_0)\otimes\I^{n+1}/\I^{n+2})=0
                           \qquad(n\ge0).
\end{equation}
Suppose we have lifted $\cE_0$ to $\cE_n$. Put $m=\rk\cE_0$. The classifying morphism
$a_n\colon\X_n\to B_{R_0}\GL_m$ is representable.
Indeed, the geometric stabilizer group schemes of the frame bundle are trivial by faithfulness on $\G$.
The inertia projection of this bundle is therefore unramified, and its identity section is a surjective open immersion.
Thus the frame bundle is an algebraic space.

Write $J=\I^{n+1}/\I^{n+2}$ and let $\mathbb L$ denote the cotangent complex.
By \cite[Theorem~1.5]{Ols}, cf.\ the proof of \cite[Lemma~4.12]{AHR}, the obstruction to lifting $a_n$ over $\X_{n+1}$ lies in
\begin{align*}
\Ext^1_{\X_n}\big(La_n^*\mathbb L_{B_{R_0}\GL_m/R_0},J\big)
  &\simeq \Ext^1_{\X_n}(\cEnd(\cE_n)^\vee[-1],J)\\
  &\simeq H^2(\G,\cEnd(\cE_0)\otimes J)=0.
\end{align*}
The last equality follows from \eqref{eq:obs}. Induction gives compatible lifts for all $n$.

Put $L=\GL_{m,R_0}$ and $P_n=\Fr(\cE_n)$. We have
\[
             P_n=\Spec B_n,\qquad \X_n=[P_n/L].
\]
Indeed $P_0$ is affine by the same homogeneous-space argument as above. Each algebraic space $P_n$ is a nilpotent thickening of $P_0$, hence is affine by \cite[\tagref{07VS}]{Stacks}.
\end{proof}

\subsection{Embedding the infinitesimal neighborhoods}
Let $P_n$ be as in Lemma~\ref{lem:faithful} and set
\[
       L=\GL_{m,R_0},\qquad B_n=\Gamma(P_n,\OO_{P_n}).
\]

\begin{lemma}\label{lem:embed}
There exists a finite free $R_0$-representation $U'$ of $L$ and a compatible system of equivariant surjections
\[
               A=\Sym_{R_0}U'\longrightarrow B_n.
\]
If $I_A=\ker(A\to B_0)$, then $B_n/I_A^{j+1}B_n=B_j$ for $0\le j\le n$.
\end{lemma}
\begin{proof}

Let $J_n=\ker(B_n\to B_0)$. Flat pullback of powers of $\I$ shows that for $0\le j\le n$,
\[
             B_n/J_n^{j+1}=B_j .
\]
Writing $p_0\colon P_0\to\G$ for the frame bundle, we get an isomorphism of graded algebras
\[
        B_0\oplus\bigoplus_{j>0}\ker(B_j\to B_{j-1})
            \simeq\Gamma\big(P_0,p_0^*\gr_{\I}\OO_\X\big).
\]
This is a finitely generated $k$-algebra. In particular the sum of its pieces in degrees $\ge2$ is a finite module over it.

Choose a finite free $R_0$-representation $U$ with an equivariant map to $B_1$ containing algebra generators in its image.
Applying Lemmas~\ref{lem:generators} and~\ref{lem:lift} with starting index $1$ gives a finite free representation $U'$ and compatible maps
\[
            A=\Sym_{R_0} U'\ \longrightarrow\ B_n
\]
surjective for every $n$.
For the last assertion let $I_A=\ker(A\to B_0)$.
Surjectivity to $B_1$ gives surjectivity from $I_A$ to $J_n/J_n^2$.
Products then give surjectivity to each successive graded piece, proving the claim by induction since $J_n^{n+1}=0$.
In particular $I_AB_n=J_n$.

\end{proof}

\subsection{Algebraization}
\begin{proof}[Proof of Theorem~\ref{thm:local} over an excellent local base]
Assume first that $S=\Spec R_0$, where $R_0$ is excellent local and $x$ lies over its closed point.
We may replace $\X$ by a quasi-compact open neighborhood of $x$.
Apply Lemmas~\ref{lem:faithful} and~\ref{lem:embed} and retain their notation.

\smallskip
\noindent\emph{Construction of a coherently complete stack.}
Write
\[
 \mathfrak n=I_A\cap A^L,\quad
 R=\widehat{(A^L)_{\mathfrak n}},\quad D=A\otimes_{A^L}R,\quad I=I_AD.
\]
The algebra $A^L$ is of finite type over $R_0$ by geometric reductivity and finite generation \cite[Theorem~6.3.3]{Alp}.
The image of $A^L$ in $B_0^L=\kappa$ contains $k$ and is a finite-dimensional domain over $k$, hence a field.
Thus $\mathfrak n$ is maximal.
By flat base change $D^{L_R}=R$.
Also $I\cap R$ is the maximal ideal, since $D/I=B_0$.
In fact $D/I^{n+1}=A/I_A^{n+1}$ as $\mathfrak n^{n+1}$ already annihilates the latter and the base change is completion at a maximal ideal.

Proposition~\ref{prop:cc} applies to $\mathcal H=[\Spec D/L_R]$ with closed substack $[\Spec B_0/L]=\G$.
Regard the compatible quotients $D/I^{n+1}\twoheadrightarrow B_n$ as a map from the structure sheaf to a formal coherent module on this pair.
Compatibility follows from $I_AB_n=J_n$.
By the equivalence the map algebraizes, and its cokernel vanishes by faithfulness.
We thus obtain an equivariant quotient $D\twoheadrightarrow D'$ and a fundamental stack
\[
                  \Z=[\Spec D'/L_R],\qquad
                  \Z_n\simeq\X_n\quad(n\ge0)
\]
with the identifications compatible. Here the ideal defining the gerbe in $D'$ is $ID'$.

The pair $(\Z,\G)$ is coherently complete.
Indeed, inside coherent sheaves on $\mathcal H$ the sheaves on $\Z$ are characterized by vanishing of the multiplication map from the defining ideal tensored with the sheaf.
Full faithfulness detects this vanishing on all thickenings.
Essential surjectivity follows by first pushing the formal system forward into the ambient system.
The stack $\Z$ is excellent since $D'$ is of finite type over a complete Noetherian local ring.
Its adequate quotient morphism to $\Spec((D')^{L_R})$ is of finite type, since $D'$ is already of finite type over $R$.

\smallskip
\noindent\emph{Equivariant algebraization.}
By coherent Tannaka duality \cite{HR}, in the form \cite[Section~1.7]{AHR}, we have
\[
             \Hom_S(\Z,\X)\ \simeq\
                           \varprojlim_n\Hom_S(\Z_n,\X).
\]
It applies since the source is quasi-excellent and the Noetherian target has affine stabilizers.
We get a morphism $\eta\colon \Z\to\X$ inducing the specified isomorphisms on the thickenings.
It is formally universal at the closed point $z$ of $\G$ by \cite[Proposition~A.14(1)]{Luna}.
Indeed all these maps of thickenings are isomorphisms.

Now apply \cite[Theorem~5.8(1)--(4)]{AHR}.
The source is Noetherian and fundamental, its adequate quotient morphism is of finite type, and $\G\to S$ is of finite type.
We obtain a finite type fundamental $\W$ with closed point $w$ and morphism $h\colon \W\to\X$ inducing isomorphisms $\W_n\simeq\Z_n$ over $\X$ for each $n$.
Thus $h$ induces an isomorphism on residual gerbes and is \'etale at $w$ by the infinitesimal criterion.
Any local Artin lifting diagram centered there factors through sufficiently high thickenings, where the map is an isomorphism.
This uses only the finite-order conclusions of the algebraization theorem.

For separated or affine diagonal apply \cite[Proposition~5.3]{AHR} to make $h$ representable or affine, respectively.
In every case we may shrink inside the \'etale locus by taking the inverse image of a principal open on the affine adequate quotient of $\W$.
The image of the closed complement misses the image of $w$ by uniqueness of the closed point in its fiber.
This shrinking preserves fundamentality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local} in general]
We follow \cite[proof of Theorem~5.6, Step~1]{AHR}.
Work over an affine neighborhood of the image $s$ of $x$ in $S$ and replace $\X$ by a quasi-compact open neighborhood of $x$.
We first construct the pointed \'etale morphism.
We impose the additional conclusions on the morphism at the end.

Suppose $S$ is excellent.
The residual gerbe at $x$ is unchanged on replacing $S$ by $\Spec\OO_{S,s}$.
Apply the preceding argument over this local ring.
The algebra, the action and the \'etale morphism are of finite presentation and hence spread out over an open neighborhood of $s$.
The fiber over $s$ is unchanged.
In particular the isomorphism of residual gerbes persists, and the resulting point is closed since it is closed in the fiber over the closed point $x$.

In general, write $S=\varprojlim S_\lambda$, where the $S_\lambda$ are affine of finite type over $\mathbb Z$.
Descend $\X$ to a finitely presented stack $\X_\lambda$ with affine stabilizers, as in the approximation step of \cite[Theorem~5.6]{AHR}.
Write $s_\lambda$ for the image of $s$.
The field $\kappa(x)$ is finite over $\kappa(s)$.
Choose a representative of $x$ over a finite extension $l/\kappa(s)$.
Since $\kappa(s)=\varinjlim\kappa(s_\lambda)$, the finite algebra $l$ descends, by its structure constants, to a finite field extension $l_\lambda/\kappa(s_\lambda)$ after increasing $\lambda$.
The object over $l$ descends as well.
Denote its image by $x_\lambda$.
Its automorphism group after extension to $l$ is the original automorphism group, since the diagram of stacks is cartesian.
Hence its stabilizer is geometrically reductive.

The point $x_\lambda$ is locally closed in the fiber over $s_\lambda$ since its residue field is finite over $\kappa(s_\lambda)$, cf.\ \cite[Remark~5.7]{AHR}.
After localizing the base at $s_\lambda$ and shrinking the stack around $x_\lambda$ we may thus assume that $x_\lambda$ is closed.
Let $(\W_\lambda,w_\lambda)\to(\X_\lambda,x_\lambda)$ be the chart obtained by the excellent local case and spreading out.
Form its base change to $S$.
Inside the fiber product $\W_\lambda\times_{\X_\lambda}\G_x$ the substack
\[
             \G_{w_\lambda}\times_{\X_\lambda}\G_x
             \simeq\G_{x_\lambda}\times_{\X_\lambda}\G_x
             \simeq\G_x
\]
is closed. Indeed $w_\lambda$ is closed in the fiber over $x_\lambda$ and $\G_x\to\X_\lambda$ factors through $\G_{x_\lambda}$. This gives the required closed residual gerbe in the pullback chart.

Finally compose with the original open immersions.
If the diagonal of $\X$ is separated or affine, apply \cite[Proposition~5.3]{AHR} to this composite and shrink on the adequate quotient as above.
This proves the theorem.
\end{proof}

\subsection{Coherent completeness for reductive quotients}
\begin{proof}[Proof of Theorem~\ref{thm:complete}]
Let $k=R/\fm$.
Apply Lemma~\ref{lem:faithful} to $BG$ along $BG_k$.
By \cite[Theorem~8.3(2)]{AHL}, the pair $(BG,BG_k)$ is coherently complete.
Thus the resulting formal vector bundle is induced by a vector bundle on $BG$.
Indeed the equivalence is symmetric monoidal and the dual bundles and their evaluation and coevaluation maps also algebraize.

The classifying morphism $BG\to B_R\GL_m$ is representable on $BG_k$.
As $BG$ is adequately affine with affine diagonal, \cite[Proposition~5.3(1)]{AHR} shows that it is affine on an open containing $BG_k$.
This open is all of $BG$ since $R$ is local.
Consequently
\[
                [\Spec A/G]\longrightarrow BG\longrightarrow B_R\GL_m
\]
is affine. Pulling back by $\Spec R\to B_R\GL_m$ gives an affine scheme $\Spec D$ of finite type over $R$ with
\[
              [\Spec A/G]\simeq[\Spec D/\GL_{m,R}],\qquad
              D^{\GL_{m,R}}=A^G=R.
\]
The ideal $I\subset D$ of the inverse image of the closed gerbe satisfies $I\cap R=\fm$.
Coherent completeness follows from Proposition~\ref{prop:cc}.
Applying \cite[Theorem~4.6 and Corollary~4.9]{AHL} to $D$ and $I$ gives cohomological properness and formal functions.
More explicitly, for every coherent sheaf $\F$ on $\X$ and $i\ge0$, $H^i(\X,\F)$ is a finite $R$-module and
\[
              H^i(\X,\F)\xrightarrow{\sim}
                   \varprojlim_n H^i(\X_n,\F|_{\X_n}).
\]
\end{proof}

\section{Existence of adequate moduli spaces}\label{sec:existence}

\subsection{The valuative criteria}
Let $S$ be a Noetherian scheme.
Recall that a quasi-compact and quasi-separated morphism $\pi\colon\X\to M$ to an algebraic space is an \emph{adequate moduli space} if $\OO_M\to\pi_*\OO_\X$ is an isomorphism and $\pi$ is adequately affine \cite{Alp}.
The latter condition means that for a surjection of quasi-coherent algebras $\cA\to\cB$ on $\X$, any section of $\pi_*\cB$ over an \'etale affine $U\to M$ has a positive power lifting to a section of $\pi_*\cA$ over $U$.

Let $R$ be a DVR over $S$ with fraction field $K$ and uniformizer $\pi$. Put
\[
 \Theta_R=[\Spec R[t]/\Gm],\qquad
 \ST_R=[\Spec(R[s,t]/(st-\pi))/\Gm],
 \quad \deg s=1,\quad \deg t=-1.
\]
In either case $0$ denotes the residual gerbe of the origin in the closed fiber. We write $T^\circ=T\setminus0$ for $T=\Theta_R$ or $\ST_R$. Thus
\[
 \Theta_R^\circ=\Theta_K\cup_{\Spec K}\Spec R,\qquad
 \ST_R^\circ=\Spec R\cup_{\Spec K}\Spec R .
\]
By definition, $\X\to S$ is $\Theta$-reductive, respectively S-complete, if
\begin{equation}\label{eq:punctured}
               \Map_S(T,\X)\longrightarrow\Map_S(T^\circ,\X)
\end{equation}
is an equivalence of groupoids for every such $R$, with $T=\Theta_R$, respectively $T=\ST_R$.
We use the maps to $S$ through $\Spec R$.
In the existence part of the valuative criterion we allow an extension of traits.
In \eqref{eq:punctured} the filling is required over $R$ itself.

\begin{lemma}\label{lem:closed}
Let $\X$ be as in Theorem~\ref{thm:criterion}.
Assume that the S-completeness condition holds for DVRs essentially of finite type over $S$.
Then the stabilizer at every closed point of $\X$ is geometrically reductive.
\end{lemma}
\begin{proof}
Let $x\in|\X|$ be closed and let $s$ be its image in $S$.
Suppose the stabilizer of a geometric representative is not geometrically reductive.
As in the proof of \cite[Proposition~3.47]{AHLH}, there is an affine morphism $B\Ga\to BG_x$ over an algebraic closure of $\kappa(x)$.
One takes a normal copy of $\Ga$ in the nontrivial unipotent radical of the reduced identity component.
The successive quotients by this subgroup, by the radical and by the reduced identity component are affine homogeneous spaces.

Both the representative and the subgroup descend to a finite extension $l/\kappa(x)$.
Affineness descends under field extension.
Since $\G_x\times_{\kappa(x)}l\to\G_x$ is finite and $\G_x\to\X$ is a closed immersion, we obtain an affine morphism
\[
                             B_l\Ga\longrightarrow\X .
\]
The filling property passes to a stack affine over $\X$.
Indeed, after filling in $\X$, one needs to extend a section of an affine morphism over $T$.
On the regular surface atlas, $j_*\OO=\OO$ for the inclusion $j$ of the puncture.
Hence the section extends uniquely, and uniqueness gives equivariance.

Take $R=l[u]_{(u)}$.
This is essentially of finite type over $S$ since $\kappa(x)/\kappa(s)$ is finite.
On the two copies of $\Spec R$ defining $\ST_R^\circ$ glue the trivial $\Ga$-torsors by $u^{-1}$.
Its class in $K/R$ is nonzero.
On the other hand,
\[
                     H^1(\ST_R,\OO_{\ST_R})=0
\]
since $\Gm$ is linearly reductive and the atlas is affine. The $l$-structure also extends uniquely. This contradicts S-completeness.
\end{proof}

\begin{lemma}\label{lem:traits}
Let $S$ be excellent and let $\X\to S$ be a quasi-separated morphism of finite type. If valuative existence holds for DVRs essentially of finite type over $S$, then $\X\to S$ is universally closed.
\end{lemma}
\begin{proof}
We first reduce to testing closedness after base change to affine schemes of finite type over $S$.
We may assume $S$ affine.
Write an arbitrary affine $S$-scheme as $T=\varprojlim T_i$ with $T_i$ affine of finite type over $S$.
Let $O\subset\X_T$ be an open containing the fiber at $t\in T$.
Choose a smooth surjection $U\to\X$ with $U$ affine of finite type over $S$.
The inverse image of $O$ in $U_T$ contains a finite union of principal opens covering the fiber at $t$.
This union descends to an open $V_i\subset U_{T_i}$ at some finite stage.
It contains the full fiber over the image $t_i$ of $t$ by faithful flatness of the residue field extension.
Its open image in $\X_{T_i}$ therefore contains the fiber over $t_i$, and the pullback of that image is contained in $O$.
Closedness at the finite stage gives a neighborhood of $t$ whose inverse image is contained in $O$, as required.

We can thus assume that $T$ is affine of finite type over $S$.
Let $\Z\subset\X_T$ be a closed substack with image $W\subset T$.
If $W$ is not closed, by constructibility there exist an integral closed subscheme $Y\subset T$ with generic point $\eta\in W$ and a point $y\in Y\setminus W$.
A finite type atlas of $\Z_\eta$ gives a lift of $\eta$ to $\Z$ over a finite extension $L/\kappa(\eta)$.

Normalize $Y$ in $L$ and choose a point $y'$ above $y$.
This normalization is finite by excellence.
Form the normalized blowup of the maximal ideal of the local ring at $y'$.
Its inverse image of $y'$ is a nonempty effective Cartier divisor.
The local ring $R$ at the generic point of any of its components is a DVR essentially of finite type over $S$, with fraction field $L$.
We have a commutative diagram
\[
\begin{array}{ccc}
 \Spec L&\longrightarrow&\Z\subset\X_T\\
 \big\downarrow&&\big\downarrow\\
 \Spec R&\longrightarrow&T .
\end{array}
\]
An extension in $\X$ after extending the trait, together with the given map to $T$, gives an extension in $\X_T$.
It factors through $\Z$ since the generic point is schematically dense.
This contradicts $y\notin W$.
\end{proof}

\subsection{Descent of the adequate moduli space}
\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
Suppose first that $\X\to M$ is an adequate moduli space, separated over $S$ in the sense of \textup{(a)}.
The stabilizers at closed points are geometrically reductive by restriction to the closed gerbes \cite[Section~9]{Alp}.
Theorem~\ref{thm:local} implies that $\X$ is locally reductive.
Now $\Theta$-reductivity and S-completeness follow from \cite[Propositions~3.21 and 3.48]{AHLH}.

Conversely, by Lemma~\ref{lem:closed} all closed points have geometrically reductive stabilizers.
Theorem~\ref{thm:local} gives a fundamental \'etale neighborhood inducing an isomorphism of residual gerbes at every closed point.
Since $|\X|$ is Noetherian, every point specializes to a closed point.
This is local reductivity in the sense of \cite[Definition~2.5]{AHLH}.
When the relative diagonal is affine, \cite[Theorem~5.4]{AHLH} applies, including the assertion about essentially finite type DVRs.

\smallskip
\noindent\emph{Separated diagonal.}
We give the descent argument since the adequate part of \cite[Theorem~5.4]{AHLH} assumes affine diagonal.
By \cite[Theorem~5.3]{AHLH}, $\X$ has unpunctured inertia.
At a closed point take a representable \'etale chart $\W\to\X$ as in Theorem~\ref{thm:local}.
It has an adequate moduli space affine over $\Spec\mathbb Z$, hence separated over $S$.
Thus $\W$ is S-complete over $S$.
It is also S-complete over $\X$, since the two fillings in $\X$ are uniquely isomorphic relative to the puncture.
Applied after base change to schemes, \cite[Proposition~3.46]{AHLH} implies that the chart is separated.
By \cite[Proposition~4.3]{AHLH}, after shrinking on its adequate space we may assume the chart is $\Theta$-surjective and inertia preserving.
We may take the shrinking to be a principal open.

Take a finite covering family of these charts with disjoint union $\X_1$ and put
\[
                  \X_2=\X_1\times_{\X}\X_1\rightrightarrows\X_1 .
\]
The map $\X_1\to\X$ satisfies both filling conditions by their versions over $S$ for source and target.
So does $\X_2\to S$ by base change and composition.
Its relative diagonal is affine since the projections are representable and separated and $\X_1$ has affine diagonal over $S$.
The affine diagonal case therefore applies to $\X_2$.

Write $M_i$ for the resulting adequate spaces.
Both projections satisfy \cite[Proposition~4.2]{AHLH}, so the squares with the induced \'etale projections $M_2\rightrightarrows M_1$ are cartesian.
Thus the higher fiber products have the corresponding adequate spaces by flat base change.
Universality \cite[Theorem~3.12]{AHR} descends the groupoid laws.

As in \cite[Section~4.2]{AHLH}, this is an equivalence relation.
Indeed a geometric isotropy arrow lifts, starting at a closed object in its fiber of $\X_1\to M_1$, to an arrow between closed objects in that fiber.
The second object is closed there by the cartesian square for the other projection.
They are isomorphic, and inertia preservation then identifies the arrow downstairs with the identity.
The isotropy is unramified with open identity section, hence trivial.
The \'etale quotient $M_1/M_2$ is an algebraic space and adequacy descends.
By \cite[Proposition~3.48]{AHLH}, the resulting space $M$ is separated over $S$.

\smallskip
\noindent\emph{Properness.}
The map $M\to S$ is of finite type by \cite[Theorem~6.3.3]{Alp}.
Since $\X\to M$ is universally closed and universally surjective, universal closedness of $\X\to S$ is equivalent to that of $M\to S$.
Apply the valuative criterion for universal closedness and, when $S$ is excellent, Lemma~\ref{lem:traits}.
\end{proof}

\subsection{Possibly nonseparated spaces}
Recall that $\X$ has \emph{unpunctured inertia} if for every closed point $x$ and every local smooth neighborhood $p\colon(U,u)\to(\X,x)$ as in \cite[Definition~3.52]{AHLH}, every connected component of $\Aut_\X(p)\to U$ meets the fiber over $u$.
Here $U$ is the spectrum of the local ring of a smooth neighborhood at a point over $x$.

\begin{corollary}\label{cor:nonsep}
Let $\X$ be of finite type over a Noetherian scheme $S$ with affine diagonal over $S$. Then $\X$ admits an adequate moduli space if and only if
\begin{enumerate}
\item every closed point of $\X$ has geometrically reductive stabilizer,
\item $\X\to S$ is $\Theta$-reductive, and
\item $\X$ has unpunctured inertia.
\end{enumerate}
If $S$ is excellent, it suffices to test \textup{(b)} on DVRs essentially of finite type over $S$.
\end{corollary}
\begin{proof}
Condition \textup{(a)} is necessary by restriction to closed gerbes and implies local reductivity by Theorem~\ref{thm:local}. Apply \cite[Theorem~4.1]{AHLH}.
\end{proof}
\section{Bridgeland stability conditions}\label{sec:bridgeland}
\subsection{The relative statement}
Let $S$ be an excellent Noetherian scheme quasi-projective over a Noetherian affine scheme.
Let $g\colon X\to S$ be a flat projective morphism with $X$ of finite Krull dimension and let $\cD\subset\Db(X)$ be an $S$-linear strong semiorthogonal component of finite cohomological amplitude in the sense of \cite[Section~3]{BL}.
For $T\to S$ write $\cD_T$ for the base change of $\cD$.
Let $\sigma$ be a stability condition on $\cD$ over $S$ in the sense of \cite[Definition~21.15]{BL}.
We denote the class lattice by $\Lambda$ and the central charge by $Z$.

For $v\in\Lambda$ and $\phi\in\mathbb R$ with $Z(v)\in\mathbb R_{>0}e^{i\pi\phi}$, let $\MM_\sigma(v,\phi)$ denote the stack of $T$-perfect complexes on $X_T$ whose geometric fibers lie in the corresponding components and are semistable of class $v$ and phase $\phi$.
Here $T$-perfect means pseudo-coherent of finite Tor amplitude over $T$.

\begin{theorem}\label{thm:relative}
In the above setting, there is an adequate moduli space
\[
               \MM_\sigma(v,\phi)\longrightarrow M_\sigma(v,\phi)
\]
such that $M_\sigma(v,\phi)$ is proper over $S$.
\end{theorem}

\begin{proof}
Write $\MM=\MM_\sigma(v,\phi)$.
By shifting the objects and replacing the class by its negative if necessary, we may assume that $0<\phi\le1$.
By \cite[Lemma~21.22 and Theorem~21.24(2)]{BL}, $\MM$ is algebraic of finite type over $S$ and satisfies valuative existence for DVRs essentially of finite type over $S$.
For two families $E,F$ over $T$ and every geometric point $t$ of $T$ we have
\[
                      \Hom(E_t,F_t[-i])=0\qquad (i>0).
\]
The two relative Hom functors are affine of finite presentation by \cite[\tagref{0DLB}]{Stacks}. Pairs of mutually inverse maps are cut out by closed equations. Hence $\MM$ has affine diagonal.

By Theorem~\ref{thm:criterion} it remains to check the two filling conditions over these DVRs. We give the derived analogue of \cite[Lemmas~7.16 and 7.17]{AHLH}.

\smallskip
\noindent\emph{The relative heart.}
Let $R$ be a DVR essentially of finite type over $S$ with uniformizer $\pi$, fraction field $K$ and residue field $\kappa$.
Let $\cA_R$ be the heart of the relative Harder--Narasimhan structure on $\cD_R$.
We take intersections, kernels and quotients in $\cA_R$.
The relative fixed-phase category $\PPs_R(\phi)$ need only be quasi-abelian.
We use the following properties of relative slicings.
\begin{enumerate}
\item Relative flatness for objects of the heart is equivalent to $R$-torsion freeness. In particular the families in the tests are torsion-free objects of $\cA_R$.
\item Closed-fiber pushforward is exact on hearts, identifies $\cA_\kappa$ with the objects killed by $\pi$, and preserves the phase of semistable objects. Restriction to $K$ is exact.
\item A quotient in $\cA_K$ of the generic fiber of a flat family in $\cA_R$ extends uniquely as a flat quotient.
\end{enumerate}
See \cite[Lemmas~6.7 and 6.9, Corollary~6.10, Lemmas~6.12, 10.11--10.12, Proposition~11.11, Lemmas~11.12 and 13.12, Proposition~17.6 and Corollary~20.10]{BL}.
The torsion theory required for flat quotients is available over the indicated traits.
The numerical classes are constant in families.
All semistability statements over fields are compatible with field extensions.
Below we suppress the exact pushforward from the closed-fiber heart.
In particular $E/\pi E$ means the special fiber of an $R$-flat object in this convention.

\smallskip
\noindent\emph{Graded complexes.}
Put $B=R[t]$ or $B=R[s,t]/(st-\pi)$.
We explain how we pass from a graded diagram $(E_j)_{j\in\mathbb Z}$ in $\cA_R$ with a $B$-action to an equivariant complex on $X_R\times_R\Spec B$.
The algebra $B$ is graded free as an $R$-module.
For all $j,j'$ we have
\[
                         \Hom(E_j,E_{j'}[-i])=0\qquad(i>0).
\]
Consequently the mapping spaces for a module operation with any number of $B$-inputs are discrete.
Indeed they are products of mapping spaces between the $E_j$, by decomposing the homogeneous parts of the tensor powers of $B$ into copies of $R$.
Thus the module identities in the heart give a coherent action in the graded derived category, with contractible choices of homotopies.
The equivalence between such modules and equivariant complexes follows from the affine module equivalence on affine opens, followed by descent on $X_R$.

For each of our diagrams only finitely many $E_j$ occur up to isomorphism.
Each tail is zero or obtained by iterating isomorphisms given by a homogeneous generator of $B$.
Hence in the ordinary $t$-structure the cohomology sheaves are bounded and coherent over $\OO_{X_R}\otimes_R B$.
Since $\Spec B$ is regular of dimension two, the complex is perfect relative to $\Spec B$.
Membership in the base changed component can be checked on fibers by \cite[Lemma~9.3]{BL}.
Thus it suffices to identify the restriction to the puncture and compute the derived fiber at the origin.

\smallskip
\noindent\emph{The $\Theta$-test.}
A punctured test is a family $E$ over $R$ and a finite descending filtration of $E_K$ with graded pieces of phase $\phi$.
Indeed, for the graded complex over $K[t]$ with $\deg t=-1$, the successive cones of $t:F_{j+1}\to F_j$ are the weight pieces at zero.
They are summands of the graded semistable fiber.
The diagram starts at zero for $j\gg0$ and stabilizes at $E_K$ for $j\ll0$.
The assertions about the tails follow by taking the bounded coherent cohomology of the graded complex, using finite generation and localization at $t$.
The triangles
\[
                F_{j+1}\longrightarrow F_j\longrightarrow
                              (F\otimes^{\mathbf L}_{K[t]}K)_j
\]
therefore give short exact sequences in the generic heart by descending induction on $j$. This gives the asserted filtration.

Extend each quotient $E_K/F_j$ uniquely to a flat quotient of $E$.
The kernels $\widetilde F_j$ are nested because morphisms to torsion-free targets which vanish generically are zero.
Their successive quotients are torsion free, as subobjects of the flat quotients.
On the special fiber every filtration step has central charge on the ray of $\phi$ or is zero by constancy.
Since $E_\kappa$ is semistable, each step and each graded piece is consequently semistable of that phase when nonzero.
The Rees diagram $(\widetilde F_j,t)$, with $t$ acting by the inclusions, is the desired filling.
In fact its fiber at the origin is the direct sum of the special fibers of $\widetilde F_j/\widetilde F_{j+1}$, since all the quotients are flat.

\smallskip
\noindent\emph{The S-test.}
The two families $E,F$ are identified generically.
They are commensurable lattices in their common generic object.
Indeed the relative Hom groups localize to the generic Hom groups by pseudo-coherence of the source and boundedness of the target.
This follows on affines using bounded-above resolutions by finite free modules and then by finite \v Cech descent.
Clear denominators in the two inverse maps.
Their compositions are powers of $\pi$ times the identity since the targets are torsion free.
Thus the two lattices can be compared as subobjects of a common rescaling, or inside their common localization in $\operatorname{Ind}(\cA_R)$.

Set $I_j=E\cap\pi^j F$. In every finite range these intersections can be taken inside a single rescaling of $E$ in $\cA_R$. Give the graded family the action
\[
          t:I_j\hookrightarrow I_{j-1},\qquad
          s:I_j\xrightarrow{\pi} I_{j+1},\qquad st=\pi .
\]
The two tails are $E$ for $j\ll0$ and $\pi^j F$ for $j\gg0$.
Inverting $t$ or $s$ and taking the degree-zero piece recovers respectively $E$ or $F$ with the prescribed identification over $K$.
At the origin, the Koszul complex in weight $j$ is
\[
 I_j\xrightarrow{(1,-\pi)} I_{j-1}\oplus I_{j+1}
          \xrightarrow{(\pi,1)} I_j .
\]
It is exact in the first two positions because
\[
                \pi I_{j-1}\cap I_{j+1}=\pi I_j .
\]
The spectral sequence for the finite Koszul complex with respect to the relative $t$-structure has only its last cohomology left.
Thus the pushforward of the derived fiber at the origin has weight pieces
\[
                 Q_j=I_j/(\pi I_{j-1}+I_{j+1}) .
\]
They are killed by $\pi$ and thus belong to $\cA_\kappa$ by the description of closed-fiber pushforward.
To see that the actual derived fiber lies in $\cD_\kappa$, note that its pushforward belongs to $\cD_R$ by the Koszul calculation.
Pushforward along $X_\kappa\to X_R$ respects the base changed semiorthogonal decompositions and is conservative.
Applying it to the projection triangles shows that all the other components of the fiber vanish, cf.\ \cite[Section~3]{BL}.
The exact and conservative functor from $\cD_\kappa$ to $\cD_R$ induced by closed-fiber pushforward reflects membership in the heart.
To prove semistability use the two filtrations
\[
 D_j=\operatorname{im}(I_j\to E/\pi E),\qquad
 A_j=\operatorname{im}(\pi^{-j}I_j\to F/\pi F).
\]
The first is decreasing and the second increasing. The identities $I_j\cap\pi E=\pi I_{j-1}$ and $I_j\cap\pi^{j+1}F=I_{j+1}$ yield
\[
             D_j/D_{j+1}\simeq Q_j\simeq A_j/A_{j-1}.
\]
These identities hold in the closed-fiber heart.
For $p(U)=\Im(e^{-i\pi\phi}Z_\kappa(U))$, semistability gives $p(D_j),p(A_j)\le0$.
Here $p$ is additive and we set $p(0)=0$.
The graded descriptions give
\[
           p(D_j)+p(A_{j-1})=\sum_{l\ge j}p(Q_l)+\sum_{l<j}p(Q_l)
                            =p(E_\kappa)=0.
\]
All these values vanish.
Each nonzero $D_j$ has phase $\phi$ since $0<\phi\le1$, and is semistable as a subobject of $E_\kappa$ of that phase.
A destabilizing subobject of a successive quotient would pull back to a destabilizing subobject of the corresponding step.
Thus each nonzero $Q_j$ is semistable of phase $\phi$.
The finite sum of the $Q_j$ has the required class.
This gives the S-filling.

For both tests the filling is unique relative to the puncture.
The relative Isom is affine and sections over the punctured regular surface extend across codimension two.
Equivariance follows by uniqueness.

This proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:brid}]
Take $S=\Spec k$ and $\cD=\Db(X)$ in Theorem~\ref{thm:relative}, using \cite[Remark~8.18]{LLL}.
\end{proof}

\subsection{Projective schemes}
Let $i\colon X\hookrightarrow Y=\PP^n_k$ be a closed immersion. Consider the lattice
\[
         \Lambda_i=\im\big(K_0(\Db(X_{\bar k}))
                 \xrightarrow{i_*}K_{\rm num}(\Db(Y_{\bar k}))\big).
\]
The class of $E$ in this lattice is determined by the polynomial $\chi(E(m))$.
By \cite[Proposition~10.2 and Theorem~10.3]{LLL} there exists $a_0>0$ such that for every $a>a_0$ and $b\in\mathbb R$ there are stability conditions
\[
    \sigma_Y=\sigma_{\PP^n}^{a,b},\qquad
    \sigma_X=i^\sharp\sigma_Y,\qquad
    \PPs_X(\phi)=\{E\in\Db(X):i_*E\in\PPs_Y(\phi)\}
\]
with the same description after field extension.
Thus Corollary~\ref{thm:brid} gives proper adequate moduli spaces for every such pair of parameters and every class and phase.
In particular no further lower bound on $a$ is needed for properness.

\begin{example}
Let $x$ be a geometric point on a smooth curve. For a geometric stability condition, $\OO_{2x}$ is semistable since it is an extension of $\OO_x$ by $\OO_x$. We have
\[
 \Aut(\OO_{2x})\simeq\big(\bar k[\epsilon]/(\epsilon^2)\big)^\times
                   \simeq\Gm\times\Ga,\qquad
 \Aut(\OO_x\oplus\OO_x)\simeq\GL_2.
\]
The former object specializes to the latter by scaling the extension class. This illustrates why imposing reductivity at every point of the semistable stack would exclude basic examples.
\end{example}

\subsection{Pushforward of semistable objects}
We record a criterion for the morphism induced by $i$ to be finite on adequate moduli spaces.
Write $\MM_X$ and $\MM_Y$ for the two semistable stacks with fixed class $v\in\Lambda_i$ and phase $\phi$, and $M_X$ and $M_Y$ for their adequate moduli spaces.

\begin{proposition}\label{prop:push}
Suppose that $\sigma_X=i^\sharp\sigma_Y$ as above.
Fix a graded free resolution of the homogeneous ideal of $X$.
Assume that for every twist $-m$ in this resolution and every geometric semistable object $E$ on $Y$ of phase $\psi$,
\begin{equation}\label{eq:strict}
                     E(-m)[1]\in\PPs_Y(>\psi).
\end{equation}
Then $i_*\colon\MM_X\to\MM_Y$ is a closed immersion and the induced morphism $M_X\to M_Y$ is finite.
\end{proposition}

For $\sigma_Y=\sigma_{\PP^n}^{a,b}$ there is a single $a_1\ge a_0$ such that the proposition applies to every $a>a_1$, $b\in\mathbb R$, $v$ and $\phi$.
Indeed for each $m$ in the resolution, \cite[Lemma~5.8]{LLL} gives
\[
                \PPs_Y\prec\PPs_Y\otimes\OO_Y(-m)[1]
\]
for $a$ sufficiently large, uniformly in $b$. By \cite[Lemma~3.13]{LLL} this gives \eqref{eq:strict}. Take the maximum of the bounds for the finitely many twists.

\begin{proof}
The case $X=Y$ is immediate.
Let $A=i_*\OO_X$ with unit $u$ and multiplication $\mu$.
All tensor products of complexes will be derived.
For $E\in\PPs_Y(\phi)$ the resolution of $\I_X$ and \eqref{eq:strict} give
\[
             \operatorname{cone}(u)\otimes E=\I_X[1]\otimes E
                         \in\PPs_Y(>\phi).
\]
Indeed the remaining shifts in the resolution are nonnegative.
The triangle with first map $E\to A\otimes E$ shows that $A\otimes E\in\PPs_Y(\ge\phi)$.
Applying the same argument to the Harder--Narasimhan factors and iterating, we get
\[
             A^{\otimes r}\otimes E\in\PPs_Y(\ge\phi),\qquad r\ge0.
\]
Base change to an affine finite type chart $T\to\MM_Y$ with family $E$ on $Y_T$.
It suffices to work with affine tests over this chart.
Write $p\colon Y_T\to T$, and denote the pullback of $A$ by the same letter.
The complexes
\[
 K_r=Rp_*R\mathcal{H}om_{Y_T}(A^{\otimes r}\otimes E,E)
                     \qquad (r\ge0)
\]
are perfect and commute with arbitrary base change, since $Y$ is smooth projective, $A$ perfect and $E$ relatively perfect. By the phase bound, at every closed point $t$ of $T$,
\[
 \Hom(A_t^{\otimes r}\otimes E_t,E_t[-j])=0\quad(j>0).
\]
Indeed the source has phases at least $\phi$ and the target has phase $\phi-j$.
The fiber criterion and the Jacobson property of $T$ imply that $K_r$ has Tor amplitude in $[0,N_r]$ for some $N_r$.
The mapping spaces on affine tests are discrete, and the scheme of such maps is
\begin{equation}\label{linear}
   L_r=\Spec_T\Sym_{\OO_T}H^0(K_r^\vee).
\end{equation}
For example, locally write $K_r$ by vector bundles in nonnegative degrees.
A degree-zero map is an element of the first term killed by the first differential, which gives \eqref{linear} over every base change.

\smallskip
\noindent\emph{Actions in the derived category.}
Since $i$ is affine we have an equivalence of stable $\infty$-categories
\[
      D_{\rm qc}(X_T)\simeq
      \operatorname{Mod}_{A}\big(D_{\rm qc}(Y_T)\big)
\]
under which $i_*$ is the forgetful functor.
This follows by the affine module equivalence on affine opens and descent, or by the free-module adjunction.
The underlying derived object detects bounded coherent cohomology and relative finite Tor amplitude here.
Indeed ordinary pushforward by the finite closed immersion is exact and conservative, and commutes with tensoring from the base.
One may check the family condition first on Noetherian test schemes and then use finite presentation of the stacks and the schemes in \eqref{linear}.
The class and semistability conditions on the lift are automatic by the definition of $\Lambda_i$ and of the pullback slicing.

For clarity, an action on $E$ amounts exactly to a point $\rho\in L_1$ satisfying
\begin{equation}\label{relations}
 \rho\circ(u\otimes 1)=1_E,\qquad
 \rho\circ(\mu\otimes1)=\rho\circ(1\otimes\rho).
\end{equation}
To see why these ordinary equations suffice, the operation spaces for an associative algebra and a left module have profiles
\[
           \Map(A^{\otimes r},A),\qquad
           \Map(A^{\otimes r}\otimes E,E).
\]
The former are discrete since $A$ is a sheaf and its derived tensor powers lie in ordinary degrees $\le0$.
The latter are discrete by the preceding calculation for every $r$.
Consequently all required homotopies, whenever the two composites agree, form contractible spaces of choices.
Equivalently the endomorphism operad restricted to these profiles is equivalent to its sets of components.
With the algebra and underlying object fixed, the fiber is precisely the ordinary set of unital associative actions.
In particular there are no residual automorphisms over the given identification with $E$.
The equations in \eqref{relations} are closed conditions with targets $L_0$ and $L_2$.

\smallskip
\noindent\emph{Uniqueness in families.}
Precomposition with $u\otimes1$ gives $L_1\to L_0$. It is injective over every closed point $t$ of $T$, since
\[
      \Hom\big(\I_{X_t}[1]\otimes E_t,E_t\big)=0
\]
by the strict bound above. In fact $L_1\to L_0$ is a closed immersion. The morphism of coherent modules
\[
                      H^0(K_0^\vee)\longrightarrow H^0(K_1^\vee)
\]
is surjective over all closed points, hence surjective by Nakayama.
Here $H^0$ of the duals commutes with base change since the duals are represented in nonpositive degrees.
Pulling the closed immersion back by the identity section of $L_0$ imposes the unit equation and gives a closed subscheme of $T$.
Associativity cuts out a further closed subscheme.
This proves the assertion about stacks by smooth descent.

Finally write $j=i_*$ and $q\colon\MM_Y\to M_Y$. The composite $q\circ j$ is adequately affine. Its factorization
\[
          \MM_X\longrightarrow
          \Spec_{M_Y}(q_*j_*\OO_{\MM_X})\longrightarrow M_Y
\]
has first arrow an adequate moduli space by the relative spectrum construction.
The second arrow is finite by coherence of $q_*j_*\OO_{\MM_X}$ \cite[Theorem~6.3.3]{Alp}.
Universality of the adequate moduli space identifies the middle term with $M_X$.
\end{proof}
\subsection{Equivariant objects and objects with an algebra action}\label{sec:linearization}

We retain the assumptions of Theorem~\ref{thm:relative}. Let $\Gamma$ be a finite group acting on $X$ over $S$ and put $T_g=(g^{-1})^*$ for $g\in\Gamma$. Assume that on each field fiber, including after field extension, the $T_g$ preserve the semiorthogonal component, the slicing and the class $v$. Let $\cB$ be a finite locally free associative unital $\OO_S$-algebra. We denote by
\[
                \MM_{\sigma}^{\Gamma,\cB}(v,\phi)
\]
the stack of families $E\in\MM_\sigma(v,\phi)$ with a $\Gamma$-linearization and a commuting left $\cB$-action. More precisely, over $T\to S$ the additional data are morphisms
\[
       \lambda_g\colon T_g(E)\xrightarrow{\sim}E,\qquad
       \rho\colon\cB_T\otimes E\longrightarrow E
\]
in the derived category of $X_T$. We suppress pullback of $\cB_T$ to $X_T$. We require $\rho$ to be unital and associative, and
\[
       \lambda_{gh}=\lambda_g\circ T_g(\lambda_h),\qquad
       \lambda_g\circ T_g(\rho)=\rho\circ(1\otimes\lambda_g).
\]
Semistability is imposed on the underlying object. For the relation between equivariant categories and fixed loci of moduli spaces of stable objects over $\mathbb C$, see \cite{BO}.

\begin{theorem}\label{thm:actions}
The stack $\MM_{\sigma}^{\Gamma,\cB}(v,\phi)$ has an adequate moduli space proper over $S$. The forgetful morphism induces a finite morphism
\[
                M_\sigma^{\Gamma,\cB}(v,\phi)\longrightarrow M_\sigma(v,\phi).
\]
There is no invertibility assumption on $|\Gamma|$.
\end{theorem}

\begin{proof}
Put $\Y=\MM_{\sigma}^{\Gamma,\cB}(v,\phi)$ and $\MM=\MM_\sigma(v,\phi)$. We first show that the forgetful morphism $f\colon\Y\to\MM$ is affine of finite presentation. For a family $E$ the $\lambda_g$ are parametrized by relative Isom schemes and $\rho$ by a relative Hom scheme. These schemes are affine of finite presentation by the same negative Ext vanishing as in Theorem~\ref{thm:relative}. The relations are closed equations in these schemes. This also gives descent for the additional data.

The stack $\Y$ is thus of finite type with affine diagonal. Both filling conditions pass from $\MM$ to $\Y$. Indeed, after filling in $\MM$ we have to extend a section of an affine morphism over a punctured test surface. This follows from the extension of sections in the proof of Lemma~\ref{lem:closed}.

\smallskip
\noindent\emph{An equivariant flat quotient.}
After a shift we may assume $0<\phi\le1$. Let $R$ be a DVR essentially of finite type over $S$, with fraction field $K$ and residue field $\kappa$. Given $(F,\lambda,\rho)\in\Y(K)$, extend $F$ to $E\in\MM(R)$ by \cite[Lemma~21.22]{BL}. Form
\[
                D=\cB_R\otimes_R\bigoplus_{g\in\Gamma}T_g(E).
\]
This family has a left $\cB_R$-action by multiplication and a $\Gamma$-linearization by permutation of the summands. They commute. The morphism
\[
 q_K\colon D_K
 \xrightarrow{\,1\otimes(\lambda_g)_g\,}
 \cB_K\otimes_K F\xrightarrow{\,\rho\,}F
\]
respects both actions and is a split epimorphism on underlying objects, using the unit and the identity summand.

In the relative heart $\cA_R$ of Theorem~\ref{thm:relative}, extend $q_K$ to the unique flat quotient
\begin{equation}\label{eq:actionquot}
                   0\longrightarrow P\longrightarrow D
                  \xrightarrow{q} Q\longrightarrow0,
\end{equation}
by \cite[Proposition~11.11, Lemma~11.12 and Corollary~20.10]{BL}. The kernel is torsion free, and the sequence remains exact on both fibers. We claim that $Q$ belongs to $\MM(R)$. In fact $D_\kappa$ is semistable of phase $\phi$ and $Q_\kappa$ has class $v$ by constancy. For
\[
                p(U)=\Im\big(e^{-i\pi\phi}Z(U)\big)
\]
we have $p(Q_\kappa)=0$, and every quotient of $Q_\kappa$ has nonnegative $p$ since it is a quotient of $D_\kappa$. This proves the claim. The kernel on each fiber is zero or semistable of the same phase.

The composite
\[
       \cB_R\otimes_R P\longrightarrow \cB_R\otimes_R D
                    \longrightarrow D\xrightarrow{q}Q
\]
vanishes generically, hence vanishes since $Q$ is torsion free. Thus the algebra action descends to $Q$. For $h\in\Gamma$, applying $T_h$ to the triangle of \eqref{eq:actionquot} gives another short exact sequence in $\cA_R$. Indeed its three terms are flat objects of the heart by the fiberwise criterion \cite[Lemmas~10.11 and 10.12]{BL}, since we have just determined the phases of their fibers. Under $T_h(D)\simeq D$ the resulting quotient and $q$ agree generically via $\lambda_h$. Uniqueness of the flat quotient gives an isomorphism $T_h(Q)\simeq Q$ extending $\lambda_h$. The cocycle and commutation identities hold by restriction to the generic fiber and torsion freeness. This proves valuative existence for $\Y$.

\smallskip
\noindent\emph{Finiteness.}
By Theorem~\ref{thm:criterion} the adequate space $N$ of $\Y$ exists and is proper over $S$. Write $\pi\colon\MM\to M$ for the space of Theorem~\ref{thm:relative} and $u=\pi\circ f$. Since $f$ is affine, $u$ is adequately affine. The factorization
\[
                 \Y\longrightarrow\Spec_M(u_*\OO_\Y)\longrightarrow M
\]
has first arrow an adequate moduli space by \cite[Proposition~4.2.1 and Lemma~4.2.3]{Alp}. Hence $N\simeq\Spec_M(u_*\OO_\Y)$ by universality. The induced morphism $N\to M$ is affine and proper, hence finite.
\end{proof}

\begin{example}\label{ex:actions}
Taking $\cB=\OO_S$ gives the result for linearized objects. The image in $M_\sigma(v,\phi)$ lies in the fixed locus. The statement does not require every fixed object to admit a linearization.

Let $S=\Spec k$, $\Gamma=\{1\}$ and $H$ be a finite group scheme over $k$ acting trivially on $X$. Taking $\cB=k[H]^\vee$ with the convolution product gives the result for objects with an $H$-action. In particular, for $H=\alpha_p$ in characteristic $p$ this is the stack of pairs
\[
               (E,N),\qquad E\in\MM_\sigma(v,\phi),\qquad
               N\in\End(E),\qquad N^p=0.
\]
Indeed $k[\alpha_p]^\vee\simeq k[u]/(u^p)$, with $u$ dual to the linear term. For $0\le i<p$, $u^i$ is $i!$ times the functional dual to $t^i$ in $k[t]/(t^p)$.
\end{example}

\begin{corollary}\label{cor:nilpotent}
Fix $m\ge1$. The adequate moduli space $N_m$ of pairs $(E,u)$ as in Example~\ref{ex:actions} with $u^m=0$ exists in every characteristic. The zero section induces an isomorphism
\[
                       M_\sigma(v,\phi)_{\red}
                           \xrightarrow{\sim}(N_m)_{\red}.
\]
\end{corollary}
\begin{proof}
Take $\cB=k[t]/(t^m)$ in Theorem~\ref{thm:actions}. The zero section is a closed immersion since the forgetful map is finite. It suffices to prove surjectivity on geometric points. After passing to an algebraically closed extension any such point is represented by a pair $(E,u)$. In the abelian category of objects of phase $\phi$ consider
\[
            0=F_0\subset F_1\subset\cdots\subset F_m=E,
                \qquad F_j=\ker(u^j).
\]
Since $u(F_j)\subset F_{j-1}$, the action on the associated graded is zero. The Rees family of this filtration, constructed as in the $\Theta$-test of Theorem~\ref{thm:relative}, with the endomorphism induced by $u$, specializes $(E,u)$ to $(\bigoplus_j F_j/F_{j-1},0)$. These two objects have the same image in $N_m$ since the map from $\Theta$ to the algebraic space $N_m$ factors through a point. This proves the assertion.
\end{proof}

\section{Semistable reduction for weak strata}\label{sec:weak}

Let $k$ be a field of arbitrary characteristic and let $\X$ be an algebraic stack locally of finite type over $k$ with affine diagonal. Put
\[
      \Theta=[\A^1/\Gm],\qquad \Filt(\X)=\Map(\Theta,\X),
      \qquad \ev_1\colon\Filt(\X)\longrightarrow\X.
\]
Here $\ev_1$ denotes evaluation at $1$.
We take the action on points of $\A^1$ to be $t\mapsto at$ for $a\in\Gm$, which amounts to inverting the group parameter if necessary.
A filtration is \emph{split} if it factors through $\Theta\to B\Gm$.
A point of the stack of split filtrations is given by an object $x$ and a homomorphism $\lambda\colon\Gm\to\Aut(x)$.

\begin{definition}
A \emph{weak $\Theta$-stratum} is an open and closed substack $\cE\subset\Filt(\X)$ such that $\ev_1|_{\cE}$ is finite and radicial.
For a $\Theta$-stratum this morphism is required to be a closed immersion.

A well-ordered weak $\Theta$-stratification is an increasing open exhaustion $(\X_{\le c})_c$ indexed by a well-ordered set, starting with $\X^{\ssm}$.
For every index $c$ after the first, the complement of $\X_{<c}=\bigcup_{d<c}\X_{\le d}$ in $\X_{\le c}$ is the image, as a closed set, of a weak $\Theta$-stratum of $\X_{\le c}$.
\end{definition}

Alper, Halpern-Leistner and Heinloth proved elementary modification for $\Theta$-strata \cite[Theorem~6.3]{AHLH}.
We prove the following extension.
In particular no smoothness assumption on the stabilizers in the unstable strata is needed.
\begin{theorem}[Elementary modification for weak strata]\label{thm:modification}
Let $\mathcal E\subset\operatorname{Filt}(\X)$ be a weak $\Theta$-stratum, put $e=\mathrm{ev}_1|_{\mathcal E}$, and write $Z=|e(\mathcal E)|$.
Let $\xi\colon \Spec R\to\X$ be a trait with generic point outside $Z$ and special point in $Z$.
There is an extension of DVRs $R\subset R'$ with finite fraction field extension and an elementary modification of $\xi_{R'}$ whose special point is outside $Z$.
In particular the semistable reduction conclusion of \cite[Theorem~6.5]{AHLH} holds for a well-ordered weak $\Theta$-stratification.
\end{theorem}

Here an elementary modification is a map from $\ST_{R'}$ with the given trait on one branch and the modified trait on the other.
The argument below only uses the underlying closed set $Z$.
We shall cut a smooth chart along the directions of the opposite action before making the modification.

\subsection{The opposite attracting locus}
Work over an algebraically closed extension $k'$ of $k$.
Let $U$ be affine of finite type with a $\Gm$-action and a morphism $[U/\Gm]\to\X_{k'}$ such that $h\colon U\to\X_{k'}$ is smooth.
Let $u$ be a fixed point, $x=h(u)$ and $\lambda\colon \Gm\to G=\Aut(x)$ the induced grading.
Assume the split filtration $(x,\lambda)$ belongs to $\mathcal E$.
Set
\[
 F=U\times_{\X_{k'},x}\Spec k',\quad o=(u,1),\quad
 U^-_u=\{y:\lim_{t\to0}t^{-1}y=u\},\quad
 F^-_o=\{z:\lim_{t\to0}t^{-1}z=o\}.
\]
On $F$ the action sends an isomorphism $\alpha:h(y)\to x$ to $\lambda(t)\alpha c_t(y)^{-1}$, where $c_t(y):h(y)\to h(ty)$ is the given equivariance.
Thus $o$ is fixed and on its fiber over $u$ the action is conjugation by $\lambda$.

\begin{lemma}[Opposite orbits]\label{lem:opposite}
The map $F^-_o\to U^-_u$ has set-theoretic fiber $\{o\}$ at $u$ and its image on geometric points is $U^-_u\cap h^{-1}(Z)$. Moreover,
\[
            \dim (U^-_u\cap h^{-1}(Z))=
            N:=\dim (T_oF)_{<0}.
\]
\end{lemma}
\begin{proof}
The geometric fiber of $e$ over $x$ has just one point with no automorphisms.
Thus every geometric automorphism of $x$ lifts to the split filtration.
For $g\in G(k')$, $\lambda(t)g\lambda(t)^{-1}$ extends across $0$, as seen on the affine line of the split filtration.
If $g$ represents a point of $F^-_o$ over $u$, it has limit $1$ at infinity under the same conjugation.
The resulting map $\mathbb P^1\to G$ is constant by affineness.
Hence $g=1$.

Let $y\in U^-_u$ with $h(y)\in Z$.
The inverse orbit gives a map $a\colon \Theta\to\X_{k'}$ with $a(1)=h(y)$, $a(0)=x$ and grading $-\lambda$.
It lifts to $\mathcal E$.
Indeed, the pullback of $e$ over $\A^1$ is finite and has a section over $\Gm$ induced by any lift at $1$ and equivariance.
The closure of this section with its reduced structure is finite birational over the normal line, hence isomorphic to it.
The extended section is equivariant by uniqueness.

This gives a map $b\colon \Theta\times\Theta\to\X_{k'}$ with $b(t,1)=a(t)$.
The filtration $b(0,-)$ is canonically isomorphic over $x$ to the split filtration $(x,\lambda)$ by uniqueness in the geometric fiber.
The first grading acts on it at $1$ by $-\lambda$.
This action commutes with $\lambda$, so it lifts by constant automorphisms of the split filtration.
It is the unique lift since $e$ is representable.
Hence the two gradings at the corner are
\[
                    (-\lambda,\lambda).
\]

The diagonal torus contracts the plane to the origin and acts trivially on the object there.
We claim that the family on $\A^2$ is equivariantly isomorphic to the constant family with the two displayed gradings.
Choose a smooth affine atlas piece $V\to\X_{k'}$ and a lift of $x$ to $V$.
Its pullback to the plane is affine by the affine diagonal, smooth over the plane, and has a diagonally fixed point above the origin.
Lift that point to a diagonally equivariant section over the successive thickenings of the origin.
At each step the nonempty affine space of lifts admits a fixed point by linear reductivity of the torus.

The formal section is algebraic since the image of each homogeneous function is a homogeneous power series of fixed total degree, hence a polynomial.
Its projection to $V$ is constant by contraction.
This trivializes the family for the diagonal action.
In this trivialization the full equivariance is a cocycle
\[
                \Gm^2\times\A^2\longrightarrow G .
\]
Commutativity of the two tori and triviality of the diagonal cocycle make this map invariant under diagonal scaling of the plane.
Thus it is independent of the plane coordinate and equals the action at the origin, proving the claim.

Normalize the trivialization to be the identity at the origin in the identification of $b(0,-)$ above.
It agrees with the prescribed split trivialization on that axis, since there the first torus acts by $-\lambda$ and the second by $\lambda$, so the difference is invariant under diagonal scaling and equals $1$ at zero.
On the line with second coordinate $1$ we obtain an isomorphism $h(t^{-1}y)\simeq x$ with value $1$ at $t=0$, equivariant for $-\lambda$.
Its value at $t=1$ gives the required lift of $y$ to $F^-_o$.
Conversely the image of $F^-_o$ lies in $h^{-1}(Z)$ since it maps to the object $x$.

We give the dimension argument.
By the affine diagonal assumption $F$ is affine, and it is smooth by smoothness of $h$.
Choose homogeneous functions $z_1,\ldots,z_d$ in the maximal ideal of $o$ lifting a weight basis of the cotangent space.
We use point weights $w_i$ given by $z_i(ty)=t^{w_i}z_i(y)$.
Then
\[
               \widehat\OO_{F,o}=k'[[z_1,\ldots,z_d]].
\]
The ideal of $F^-_o$ is generated by all homogeneous functions of nonnegative point weight vanishing at $o$.
In the completion this is precisely $(z_i:w_i\ge0)$, since each monomial of nonnegative weight and positive degree contains such a variable.
The coordinate ring of $F^-_o$ is positively graded for the inverse action with degree zero part $k'$.
Completion at the vertex leaves every homogeneous piece unchanged.
Thus
\[
                F^-_o\simeq\Spec k'[z_i:w_i<0]\simeq\A^N_{k'} .
\]
Since $F^-_o$ is reduced, its morphism to $U^-_u$ factors through $Y=(U^-_u\cap h^{-1}(Z))_{\red}$.
The induced morphism $F^-_o\to Y$ is surjective on geometric points and quasi-finite at $o$ by the fiber assertion.
Hence $\dim Y=N$.
\end{proof}

\subsection{Elementary modification}
\begin{proof}[Proof of Theorem~\ref{thm:modification}]
Choose the geometric special filtration in $\mathcal E$ over $\xi_\kappa$, where $\kappa$ is the residue field of $R$.
Restrict to a finite type open of $\X$ containing its graded point.
It contains the filtration and the original trait, and we only use the original $\mathcal E$ when testing membership in $Z$.
By \cite[Lemma~3.2]{AHLH} the filtration lifts to a smooth quotient chart $[U/T]\to\X$ with $U$ affine and $T$ a split torus.
Over $\bar\kappa$ this lift is given by $v\in U$ and a cocharacter of $T$.
Restrict to the action of this cocharacter, writing $u=\lim_{t\to0}tv$.
The split filtration at $u$ belongs to $\mathcal E$ by the contraction of the filtration stack.
The chart $U\to\X$ is smooth.
Thus Lemma~\ref{lem:opposite} applies after base change to $\bar\kappa$.

\smallskip
\noindent\emph{Cutting the chart.}
The reduced closed set $U^-_u\cap h^{-1}(Z)$ in the geometric special fiber is a cone for the inverse action.
By homogeneous Noether normalization choose $N$ functions $r_1,\ldots,r_N$ of strictly negative point weights on $U_{\bar\kappa}$ whose common vanishing on this set is just $u$.
Indeed this cone has dimension $N$ by Lemma~\ref{lem:opposite}, and homogeneous functions lift through the two invariant closed immersions by linear reductivity of $\Gm$.
Every point in the image of $F^-_o$ maps to the object $x$, hence belongs to that closed set.
The fiber assertion of Lemma~\ref{lem:opposite} therefore shows that
\[
         V(r_1,\ldots,r_N)\cap F^-_o=\{o\}
                       \quad\text{set-theoretically}.
\]
In particular if $d=\dim_o F$, the zero locus in $F$ has dimension at most $d-N$ at $o$.
Indeed $F^-_o$ is smooth of dimension $N$ inside the smooth scheme $F$ and is locally cut out by $d-N$ parameters there.
The $r_i$ thus form a regular sequence in the local ring of the smooth fiber at $o$.

All the point data, the isomorphism to the given special object and these functions are defined over a finite extension of $\kappa$.
Realize that extension by a DVR extension with finite fraction field extension, successively lifting monic irreducible polynomials of residue field generators.
The resulting local rings have maximal ideal generated by the old uniformizer and are DVRs.
Relabel the trait $R$.

Lift the $r_i$ homogeneously to $U_R$ and let $U'$ be their common zero scheme.
In the geometric fiber the same regular sequence calculation holds at any lift of $u$, since changing the isomorphism with $x$ acts by postcomposition on $F$ and preserves the $r_i$.
After pulling back by a smooth atlas of $\X_R$, the relative regular sequence criterion for flatness \cite[\tagref{0470}]{Stacks} shows that $U'\to\X_R$ is flat at $u$.
It is also flat at $v$, since all the cuts vanish on the attracting locus, and the flat locus is open, invariant and contains $u$.

Consequently, after another DVR extension with finite fraction field extension, $\xi$ lifts to $U'$ with special value $v$.
In detail, in the pullback to the trait cut the special fiber locally at the specified point by a system of parameters.
Krull's height theorem gives a horizontal curve through that point, since flatness makes the uniformizer a nonzerodivisor.
More explicitly, for local dimension $b+1$ the $b$ cuts leave dimension at least one and their special fiber has dimension zero.
A horizontal branch then has dimension one and is quasi-finite at the point.
The branch is generically finite over the trait by openness of the quasi-finite locus.
Normalize and localize over the point to obtain the desired DVR by the Krull--Akizuki theorem \cite[\tagref{09IG}]{Stacks}.

\smallskip
\noindent\emph{Rescaling.}
Write $w_i$ for the point weights of homogeneous algebra generators $a_i$ on the chart, so $a_i(ty)=t^{w_i}a_i(y)$.
Write $c_i$ for their values on the lifted trait.
Some $c_i$ with $w_i<0$ must be nonzero.
Otherwise the entire trait lies in the attracting locus and gives a family of filtrations with special member in $\mathcal E$, so its generic point would be in $Z$.
With $\pi$ now a uniformizer of the lifted trait, take
\[
       \frac{m}{d_0}=\min_{w_i<0,\ c_i\ne0}
                \frac{\operatorname{ord}_\pi(c_i)}{-w_i}>0,
       \qquad \varpi^{d_0}=\pi .
\]
Over the extended DVR $R'$ with uniformizer $\varpi$, use the surface $st=\varpi$. On $t\ne0$ act on the lifted trait by $t^m$. The coordinate formulas
\[
  a_i\longmapsto c_i t^{m w_i}
       = c_i\varpi^{m w_i}s^{-m w_i}\quad(w_i<0)
\]
are regular by the minimum formula, and for $w_i\ge0$ use the first expression.
All relations, including the equations of $U'$, hold by density.
Equivariance with respect to the corresponding power of the acting torus gives an elementary modification in $\X$ as in \cite[Lemma~6.7]{AHLH}.
On $t=1$ it recovers the given trait.
On $s=1$ the new geometric special value $y$ has the same weight-zero coordinates as $u$, all positive coordinates zero and at least one nonzero negative coordinate.
Thus $y\in U^-_u\setminus\{u\}$, and $r_i(y)=0$ for every $i$.
By the choice of the cuts its image lies outside $Z$.

For the last assertion of the theorem, at each step work in the first open of the exhaustion containing the special point.
After the modification its index strictly decreases.
This process stops by well-ordering.
If the trait is further extended with $\pi=a(\pi')^e$ and $a$ a unit, the earlier modifications pull back by
\[
                 s\longmapsto a(s')^e,\qquad
                 t\longmapsto (t')^e,
\]
with the $e$-th power map on the acting group. Thus the entire sequence can be taken over the last trait.
\end{proof}

\subsection{The semistable locus}
We use the sign convention that semistability means $\ell(f)\le0$ for every filtration $f$.
Compatibility with a weak stratification means that the filtration of each unstable point supplied by its stratum has positive weight.

\begin{corollary}[Semistable locus]\label{cor:semistable}
Let $\ell$ be a numerical class as in \cite[Definition~6.13]{AHLH} and let $\X^{\ssm}$ be its open semistable locus.
If it is the initial open in a well-ordered weak $\Theta$-stratification compatible with $\ell$, each of $\Theta$-reductivity, S-completeness and valuative existence passes separately from $\X$ to $\X^{\ssm}$.

Suppose $\X$ is $\Theta$-reductive and S-complete, and $\X^{\ssm}$ is quasi-compact.
Then $\X^{\ssm}$ has a separated adequate moduli space, even without the stratification.
It is proper if $\X$ satisfies valuative existence and the indicated stratification exists.
\end{corollary}
\begin{proof}
For a filtration of a semistable object the graded object is semistable exactly when the weight is zero.
Indeed the proof of \cite[Lemma~6.15, case (a)]{AHLH} uses only that the grading torus preserves the canonical destabilizing filtration of an unstable graded object.
Its orbit in the finite radicial fiber is constant because the torus is reduced.
The gluing and weight calculation of that lemma therefore apply.

In a $\Theta$-filling the generic weight is zero, hence so is the special weight.
In an S-filling the two special weights are nonpositive and opposite, hence zero.
The weight-zero criterion puts the missing point in $\X^{\ssm}$ in each case.
For valuative existence use the proof of \cite[Corollary~6.12]{AHLH} with Theorem~\ref{thm:modification}.
This last argument also works over an algebraic space, since every map from $\ST_R$ to an algebraic space factors through its good moduli space $\Spec R$.

When both filling conditions hold on $\X$, they pass to the open semistable locus independently of the stratification by \cite[Proposition~6.14(b)]{AHLH}. Apply Theorem~\ref{thm:criterion}.
\end{proof}

\section{Other moduli problems}\label{sec:other}
\subsection{Objects of an abelian category}
Let $\mathcal A$ be a locally Noetherian cocomplete $k$-linear abelian category as in \cite[Section~7]{AHLH}.
Suppose its stack $\mathcal M_{\mathcal A}$ of flat families of finitely presented objects is algebraic and locally of finite type over $k$.

\begin{corollary}\label{thm:abelian}
Let $\Y$ be one of the following substacks of $\mathcal M_{\mathcal A}$.
\begin{enumerate}
\item A quasi-compact closed substack.
\item A quasi-compact open semistable locus in a component $\nu$, for an additive function $p_\nu\colon \pi_0(\mathcal M_{\mathcal A})\to V$ to a totally ordered abelian group with $p_\nu(\nu)=0$.
Semistability means $p_\nu(F)\le0$ for every finitely presented subobject $F\subset E$ over a geometric field.
\end{enumerate}
Then $\Y$ admits a separated adequate moduli space.
In \textup{(a)} this space is proper.
In \textup{(b)} it is proper if $\Y$ is the first open in a well-ordered weak $\Theta$-stratification of the component.
\end{corollary}
\begin{proof}
The ambient stack has affine diagonal, satisfies the two filling tests for DVRs essentially of finite type over $k$, and satisfies valuative existence for such traits by \cite[Lemmas~7.16--7.18 and 7.20]{AHLH}.
These statements pass to components and to closed substacks.
In case \textup{(a)} the assertion follows immediately from Theorem~\ref{thm:criterion}.

In case \textup{(b)} the numerical function of a descending filtration is
\[
 \ell(E_\bullet)=\sum_i i\,p_\nu(E_i/E_{i+1})
                    =\sum_i p_\nu(E_i).
\]
The tails on the right vanish.
Additivity on short exact sequences follows by degeneration to the split sequence.
If $E$ is semistable then $\ell\le0$, with equality precisely when the associated graded object is semistable.
Indeed equality forces every $p_\nu(E_i)=0$.
Each successive quotient then satisfies the same subobject inequalities by taking inverse images, and so does their direct sum.
Conversely each summand of a semistable direct sum of total value zero must have value zero.

For a punctured $\Theta$-test the generic filtration has weight zero, and the weight stays constant in the ambient filling.
In an S-test the two special filtrations have opposite weights because the gradings are inverse.
Both weights are nonpositive, hence zero.
Thus both fillings stay in $\Y$, as in \cite[Remark~6.16 and Lemma~7.24]{AHLH}.

Theorem~\ref{thm:criterion} gives the separated adequate moduli space.
If the weak stratification exists, first extend the generic object to the component by \cite[Lemma~7.18]{AHLH}, and apply Theorem~\ref{thm:modification} to modify the special point.
The valuative criterion in Theorem~\ref{thm:criterion} gives properness.
\end{proof}

\begin{remark}
In case \textup{(a)} there is a uniform bound on the length of strict filtrations with finitely presented factors.
Indeed a filtration with $r$ nonzero factors degenerates to their direct sum, which still belongs to $\Y$ since $\Y$ is closed.
Scaling the factors independently gives a torus of dimension $r$ in the stabilizer.
The fiber dimensions of the inertia of $\Y$ are bounded.
\end{remark}

\subsection{Parahoric bundles on a curve}
We apply Theorem~\ref{thm:criterion} to the moduli problem of \cite[Theorem~8.1]{AHLH}.
Here $k$ is algebraically closed, $C/k$ is a smooth connected projective curve and $\mathcal H/C$ is a parahoric Bruhat--Tits group scheme with connected fibers as in \cite[Section~3.A]{Hei}.
Assume that its generic fiber is semisimple and splits over a tamely ramified extension of $k(C)$.
Fix an admissible parameter in the sense of \cite[Section~8]{AHLH}.
Thus $L=L_{\det,\chi}$ is ample on each local affine Grassmannian and satisfies the inequalities of \cite[Section~3.F]{Hei}.
We use the convention that a destabilizing filtration has positive weight.

\begin{corollary}\label{thm:parahoric}
Fix a connected component $\mathcal B$ of $\operatorname{Bun}_{\mathcal H}$. Then the semistable locus $\mathcal B^{\chi\text{-}\ssm}$ admits a proper adequate moduli space.
\end{corollary}
\begin{proof}
The stack of torsors is locally of finite type with affine diagonal.
The semistable open in the specified component is of finite type by \cite[Proposition~3.18]{Hei}.
The component satisfies valuative existence by the affine Grassmannian construction of \cite[Propositions~2.10 and 3.3]{Hei}.
In fact a generic torsor, after a finite extension, is trivialized off a divisor.
Extend the divisor in the symmetric power of the curve and the modification by ind-properness.

\smallskip
\noindent\emph{The unstable strata.}
We recall the part of the proof of \cite[Lemma~8.2]{AHLH} which gives a weak stratification.
Its inputs are the Rees description of filtrations, existence and uniqueness of the maximizing parabolic reduction with its normalized ray, specialization with strict increase unless the reduction extends, and finiteness of the possible types on bounded families.
These are the arguments of \cite[Lemma~3.9, Proposition~3.16, Lemma~3.17 and proof of Proposition~3.18]{Hei}, valid in positive characteristic.

In more detail, choose the primitive integral representative of each maximizing ray.
On the open of maximal instability at most $c>0$, filtrations realizing the value $c$ with these types form a union of components, since weight and type are locally constant.
They include their split filtrations.
Evaluation is representable and quasi-compact there by boundedness of the reductions of the specified types.
It is universally injective by uniqueness, and proper by specialization at equal instability.
Hence it is finite and radicial.
There are only finitely many instability values below any fixed bound in the component by boundedness and local finiteness.
Theorem~\ref{thm:modification} applies directly, giving valuative existence for the semistable locus.

The weight-zero criterion in the proof of Corollary~\ref{cor:semistable} applies to this weak stratification.
Indeed consistency of the canonical reduction with passage to the associated graded follows from the characterization by the inequalities for reductions to Borel subgroups as in \cite[proof of Lemma~8.2]{AHLH}.
The passage from a weak stratum to a closed immersion in characteristic zero in that proof is unnecessary here.

\smallskip
\noindent\emph{The two punctured tests.}
We spell out the positivity argument of \cite[Lemmas~8.4 and 8.5]{AHLH}.
One may extend DVRs in both tests because the diagonal is affine by \cite[Propositions~3.17 and 3.41]{AHLH}.
Use the corresponding regular test surface before quotient by $\Gm$.
For the S-test use the equivariant Grassmannian presentation of \cite[proofs of Propositions~2.10 and 3.3]{Hei}.
At the generic point of the special curve the two trivializations are adjusted by Cartan decomposition as in \cite[proof of Proposition~3.3]{Hei} so that the transition is $\lambda(\pi)$.
Away from an effective relative divisor on $C_R$ this describes the entire equivariant family.
The remaining datum is an equivariant rational map to the relative affine Grassmannian of modifications at the divisor, defined off the origin.

For the $\Theta$-test the analogous presentation can be obtained as follows.
Take the trait of bundles $E_R$ at $1$ as reference and put $A=\OO_{C_R,\eta_\kappa}$ at the generic point of the special curve.
The group of automorphisms of the torsor over $A$ is a reductive group over this DVR.
The generic filtration is a weighted parabolic reduction there over $\operatorname{Frac} A$.
Its parabolic extends over $A$ by properness of the parabolic scheme.
Choose a Levi over $A$, which exists over an affine local base.
The cocharacter in the radical torus of the Levi quotient extends over $A$ since cocharacters of a torus are an \'etale local system and $A$ is normal.
Transport it to the chosen Levi.
Over the fraction field this choice is conjugate to the given splitting by the unipotent radical and gives the same filtration with its identification at $1$.

Spreading out and enlarging an effective relative divisor $D$ gives the cocharacter on $C_R-D$ and an identification of the generic filtration there with the resulting split model.
Indeed the excluded closed set misses the generic point of the special curve and is contained in a relative divisor, by taking horizontal closures and adding divisors through the finitely many remaining special points.

On the punctured test surface the two identifications glue by their common identification at $1$.
We thus have a rational map to the Grassmannian of modifications of $E_R$ at $D$, equivariant by the action on the trivialization off $D$.
This is the twisted version of the preceding presentation.
Locally after base change the reference torsor is trivial on the formal discs at $D$, so the Grassmannian is ind-projective and its geometric special fiber is the product of the local affine Grassmannians.
Equivalently one may work over a complete DVR with algebraically closed residue field and trivialize on the discs by smoothness.
In both presentations the pullback of $L$ has strictly positive degree on every nonconstant projective curve in this fiber, by factorization over the distinct support points and the ampleness assumption.

Resolve the rational map in a projective stage by equivariant point blowups of the regular surface.
This is the surface argument of \cite[Section~2]{Hei}.
The exceptional curves form a chain between the two axes, since the successive base points are fixed and at every intersection the two weights have opposite signs, or one weight is zero in the initial $\Theta$-test.
After the first blowup the new exceptional line has nonzero action.
If the map did not extend, some exceptional curve would map nonconstantly.
Otherwise the proper graph would be quasi-finite over the normal surface, hence an isomorphism.

Order the fixed points starting from the strict transform of the positive axis.
Write $w_i$ for the destabilizing weight at the $i$-th point.
Thus with the positive axis scaled by $t\mapsto at$ this is the negative of the usual fiber weight of $L$, cf.\ \cite[proof of Proposition~2.6]{Hei}.
On each intervening line $D_i$ the weight difference is
\[
                w_{i-1}-w_i=d_i\deg(L|_{D_i}),\qquad d_i>0 ,
\]
where $d_i$ is the absolute value of the tangent weight.
Hence nonextension would force $w_0>w_{\rm last}$.
The first weight is nonpositive by semistability.
In the S-test the last weight is the negative of a semistable filtration weight, hence nonnegative.
In the $\Theta$-test the last weight equals the generic weight on the fixed axis, which is zero because the generic graded object is semistable.
Both cases give a contradiction.
The resulting map extends equivariantly by uniqueness and yields the required bundle on the full test.
At the center the two S-weights are opposite and nonpositive, or the $\Theta$-weight is zero by constancy.
The weight-zero criterion puts the center in the semistable locus.
This proves both tests.
Apply Theorem~\ref{thm:criterion}.
\end{proof}

\subsection{A Hitchin morphism for commuting endomorphisms}
Let $C$ be a smooth projective geometrically connected curve over a field $k$. Fix line bundles $L_1,\ldots,L_q$ on $C$ and integers $r>0$ and $d$. Consider tuples
\[
        (E,\theta_1,\ldots,\theta_q),\qquad
        \theta_i\colon E\longrightarrow E\otimes L_i,\qquad
        \rk E=r,\qquad \deg E=d,
\]
where $E$ is a vector bundle and
\[
           (\theta_i\otimes 1_{L_j})\circ\theta_j
                  =(\theta_j\otimes 1_{L_i})\circ\theta_i
\]
under the natural identification of the targets.
We impose slope semistability with respect to subsheaves invariant under all $\theta_i$, after extension to an algebraic closure.
Denote the stack of such semistable tuples by $\cH^{\ssm}$ and put
\[
      H=\prod_{i=1}^q\bigoplus_{j=1}^r H^0(C,L_i^{\otimes j}),
\]
viewed as an affine space. The coefficients of the $q$ characteristic polynomials give a morphism $h\colon\cH^{\ssm}\to H$.

\begin{corollary}\label{thm:higgs}
In arbitrary characteristic there is an adequate moduli space $\cH^{\ssm}\to M$. The induced morphism $M\to H$ is proper.
\end{corollary}

For $q=1$ this is the twisted Hitchin morphism for $\GL_r$, cf.\ \cite[Section~6.3]{AHLH}. For $q>1$ the base records only the individual characteristic polynomials.

\begin{proof}
\smallskip
\noindent\emph{Boundedness.}
Let $\mu_1>\cdots>\mu_b$ be the slopes of the Harder--Narasimhan factors of the underlying geometric bundle $E$.
Put $D=\max(0,\deg L_1,\ldots,\deg L_q)$.
If $\mu_j-\mu_{j+1}>D$ then the corresponding step $E_j\subset E$ satisfies
\[
                  \Hom(E_j,(E/E_j)\otimes L_i)=0\qquad(1\le i\le q).
\]
It is invariant and has slope greater than $d/r$, a contradiction.
Hence $\mu_1\le d/r+(r-1)D$, which gives boundedness.
Indeed the least slope is at least $d/r-(r-1)D$, so one fixed positive twist makes all these bundles generated by global sections with vanishing $H^1$, by Serre duality.
Over the stack of bundles the endomorphisms are parametrized by relative Hom schemes with the indicated closed commutation equations.

Semistability is open by relative Quot schemes.
On a bounded family only finitely many ranks and degrees of destabilizing subsheaves are possible, and invariance of the kernel of the universal quotient is closed.
Thus $\cH^{\ssm}$ is of finite type with affine diagonal.

\smallskip
\noindent\emph{The two filling conditions.}
We give the argument since it works without any hypothesis on the characteristic. Work in coherent modules over
\[
                    \cB=\Sym_{\OO_C}\Big(\bigoplus_i L_i^{-1}\Big)
\]
which are coherent over $\OO_C$.
This is the abelian category of coherent sheaves with the given commuting operators.
In a punctured $\Theta$-test extend the generic filtration by taking saturated intersections with the given lattice over $R$, where saturation is with respect to $\pi$.
Its quotients are flat over $R$ and have constant Hilbert polynomial.
In a punctured $\ST$-test take $I_j=E\cap\pi^j F$ as in the proof of Theorem~\ref{thm:relative}.
These constructions are preserved by all the operators.
In the second case the same Koszul calculation shows that the graded module is flat over the test surface at the origin, by the local criterion for flatness.
Outside the origin flatness is given.

Apply the two filtration arguments of Theorem~\ref{thm:relative} with the additive function
\[
                         p(U)=r\deg U-d\rk U.
\]
In the $\Theta$-test each special step has value zero.
In the $\ST$-test the opposite filtrations have $p(D_j)+p(A_{j-1})=0$, hence again all steps have value zero.
The successive quotients are semistable of value zero by taking inverse images of subobjects.
They are torsion free, since a nonzero torsion subsheaf preserved by the operators has positive value and the maximal torsion subsheaf is invariant.
On a smooth curve they are vector bundles.
The graded family therefore gives a filling in $\cH^{\ssm}$, unique by the affine diagonal.
The characteristic polynomials agree with the prescribed ones by density.

\smallskip
\noindent\emph{Extension over a trait.}
Let $R$ be a DVR with fraction field $K$ and residue field $\kappa$, and let $\Spec R\to H$ extend the invariants of a semistable tuple over $K$.
For the existence criterion we may extend $R$ so that it is complete with algebraically closed residue field.
For instance, first take a valuation ring in an algebraic extension obtained by successively adjoining lifts of residue field generators by monic polynomials lifting their minimal polynomials.
At each step the uniformizer remains a uniformizer.
Directed unions of these DVRs still have value group $\mathbb Z$.
Completing the resulting DVR preserves the residue field.
We keep the notation $R,K,\kappa$ after this extension.

Divide $\cB_R$ by the $q$ monic equations of the given characteristic polynomials, interpreted in the respective line bundles.
The resulting algebra $\cB'$ is finite locally free over $\OO_{C_R}$, locally with basis the monomials of degree less than $r$ in each variable.
By Cayley--Hamilton, $E_K$ is a $\cB'_K$-module.
Choose a coherent lattice in $E_K$ on $C_R$, take its $\cB'$-span inside the generic direct image, and take the double dual over $\OO_{C_R}$.
The result is a vector bundle $E^0$ since $C_R$ is a regular surface.
The action extends to the double dual by functoriality.
All its characteristic polynomials are the prescribed ones by restriction to the generic fiber.

\smallskip
\noindent\emph{Semistable reduction.}
We include the argument of Langton \cite{Langton} in this setting.
If $E^n_\kappa$ is unstable, let $B_n$ be its maximal destabilizing invariant subbundle and $G_n=E^n_\kappa/B_n$.
Such a $B_n$ exists by boundedness of degrees of subbundles of a fixed bundle, choosing maximal rank among those of maximal slope.
It is saturated and semistable, and every nonzero invariant subsheaf of $G_n$ has slope strictly smaller than $\mu(B_n)$.
Define
\[
                 E^{n+1}=\ker(E^n\longrightarrow G_n).
\]
This is a vector bundle, as is seen by locally lifting a basis adapted to $B_n$. On the closed fiber there is an exact sequence
\[
             0\longrightarrow G_n\longrightarrow E^{n+1}_\kappa
                        \longrightarrow B_n\longrightarrow0.
\]
Thus the slopes $\mu(B_n)>d/r$ are nonincreasing.
If the process continues indefinitely, these slopes eventually agree since their denominators are bounded.
Then the map $B_{n+1}\to B_n$ is injective, since its kernel is a subsheaf of $G_n$ of smaller slope and its image is a subsheaf of $B_n$.
The ranks eventually agree as well, so these maps are isomorphisms.
Discard finitely many terms and renumber.

Multiplication by $\pi$ induces isomorphisms
\[
            E^n/E^{n+1}=G_n\xrightarrow{\sim}G_{n+1}=E^{n+1}/E^{n+2}.
\]
Indeed this is the composite of the injection on the left of the last exact sequence and the quotient by $B_{n+1}$, which splits that sequence. It follows by descending induction that
$E^j=\pi^j E^0+E^n$ for $0\le j\le n$.
Therefore $E^0/E^n$ is flat over $R/\pi^n$, since its successive $\pi$-graded pieces are identified by multiplication with $\pi$.
The quotients form a compatible point of the closed invariant locus of the relative Quot scheme of $E^0$.
Since $R$ is complete this gives a quotient over $R$, by taking an affine open of the Quot scheme containing its special point.
Its generic fiber has the same rank and degree as $G_0$, hence slope strictly less than $d/r$.
This contradicts generic semistability.

The process terminates and proves valuative existence over $H$. The result follows from Theorem~\ref{thm:criterion}.
\end{proof}

\subsection{Twisted quiver bundles}\label{sec:quiver}
Let $C$ be as in Corollary~\ref{thm:higgs} and $Q=(Q_0,Q_1,s,t)$ a finite quiver, possibly with oriented cycles. Fix integers $r_i>0$, $d_i$ for $i\in Q_0$, line bundles $L_a$ on $C$ for $a\in Q_1$ and $\alpha\in\mathbb Q^{Q_0}$. A twisted quiver bundle consists of
\[
     E=(E_i,\theta_a),\qquad
     \rk E_i=r_i,\qquad\deg E_i=d_i,\qquad
     \theta_a\colon E_{s(a)}\longrightarrow E_{t(a)}\otimes L_a .
\]
We impose no relations on the arrows. For a nonzero subrepresentation $F$ by coherent subsheaves put
\[
    \mu_\alpha(F)=
    \frac{\sum_{i\in Q_0}(\deg F_i+\alpha_i\rk F_i)}
         {\sum_{i\in Q_0}\rk F_i}.
\]
Let $\MM^{\ssm}_{Q,\alpha}$ be the stack defined by the inequalities $\mu_\alpha(F)\le\mu_\alpha(E)$ on geometric fibers. For twisted quiver bundles and the general invariant-theoretic construction for decorated bundles, see \cite{GK,Sch}.

Put $V_i=k^{r_i}$ and
\[
    V=\bigoplus_{a\in Q_1}\Hom_k(V_{s(a)},V_{t(a)}),\qquad
    G=\prod_{i\in Q_0}\GL(V_i),\qquad A=k[V].
\]
The group $G$ acts by change of bases. Choose multihomogeneous algebra generators $f_1,\ldots,f_m$ of $A^G$, with multidegrees $\beta_1,\ldots,\beta_m\in\mathbb N^{Q_1}$ for the arrow grading. For $\beta\in\mathbb N^{Q_1}$ put $L^\beta=\bigotimes_a L_a^{\otimes\beta_a}$. Evaluating in local frames gives a morphism
\[
 h_Q\colon\MM^{\ssm}_{Q,\alpha}\longrightarrow
       H_Q=\bigoplus_{j=1}^m H^0(C,L^{\beta_j}),\qquad
 E\longmapsto (f_j(\theta))_j .
\]
Indeed invariance gives independence of the frames of the $E_i$, and multihomogeneity gives the indicated transition functions for the $L_a$.

\begin{theorem}\label{thm:quiver}
In arbitrary characteristic, $\MM^{\ssm}_{Q,\alpha}$ admits an adequate moduli space $M_{Q,\alpha}$ proper over $H_Q$. If $Q$ has no oriented cycles, $M_{Q,\alpha}$ is proper over $k$.
\end{theorem}

\begin{proof}
\noindent\emph{Boundedness and the filling conditions.}
Order together the Harder--Narasimhan slopes of all $E_i$, adding $\alpha_i$ to the slopes at vertex $i$. Let $\lambda_1>\cdots>\lambda_b$ be the distinct resulting numbers. Set
\[
 D=\max\big(\{0\}\cup
       \{\deg L_a+\alpha_{s(a)}-\alpha_{t(a)}:a\in Q_1\}\big).
\]
A gap $\lambda_j-\lambda_{j+1}>D$ gives a subrepresentation by taking at each vertex the steps with shifted slopes at least $\lambda_j$. Indeed if these steps are $F_i$, then
\[
      \Hom\big(F_{s(a)},(E_{t(a)}/F_{t(a)})\otimes L_a\big)=0
\]
for each $a$. This contradicts semistability since the weighted average of the retained slopes is strictly greater than $\mu_\alpha(E)$. Thus every shifted slope differs from $\mu_\alpha(E)$ by at most $(\sum_i r_i-1)D$. This bounds all the underlying bundles. As in Corollary~\ref{thm:higgs}, the arrow maps are parametrized by relative Hom schemes and the destabilizing subrepresentations by closed loci in products of relative Quot schemes. It follows that $\MM^{\ssm}_{Q,\alpha}$ is of finite type with affine diagonal.

Kernels, intersections and quotients of quiver sheaves are taken vertexwise. Saturation over a DVR also preserves the arrows. Thus the constructions of the two fillings in Corollary~\ref{thm:higgs} give quiver sheaves flat at every vertex. In the argument with opposite filtrations use
\[
        p(F)=\sum_i\big(\deg F_i+(\alpha_i-\mu_\alpha(E))\rk F_i\big).
\]
The graded pieces have $p=0$ and every subrepresentation has nonpositive $p$. Their torsion subsheaves form subrepresentations, so they are bundles at each vertex. This proves the two filling conditions. All the $f_j$ agree with the given sections by density.

\smallskip
\noindent\emph{A finite collection of paths.}
Let $X_a$ be the universal matrix of the arrow $a$. For a path $w$ from $i$ to $j$, write $X_w$ for the product in order of composition and $\delta(w)$ for its arrow multidegree. Include the paths of length zero. By \cite[Theorems~6.3.3 and 9.1.4]{Alp}, $A^G$ is a finitely generated $k$-algebra and
\[
                 \big(A\otimes_k\Hom_k(V_i,V_j)\big)^G
\]
is a finite $A^G$-module. The $A^G$-submodule spanned by the $X_w$ from $i$ to $j$ is therefore generated by finitely many such paths. Taking their union over all pairs, and adjoining all paths of length zero, gives a finite set $W$.

If $w\in W$ ends at $s(a)$, we can thus write
\begin{equation}\label{eq:paths}
           X_a X_w=\sum_{\substack{u\in W,\ s(u)=s(w)\\t(u)=t(a)}}
                       P_{a,w,u}(f_1,\ldots,f_m)\,X_u .
\end{equation}
Taking the homogeneous component of degree $\delta(w)+\delta(a)$, we may assume that $P_{a,w,u}$ has degree $\delta(w)+\delta(a)-\delta(u)$ for $\deg f_j=\beta_j$. Terms with a negative coordinate in this difference are zero.

\smallskip
\noindent\emph{Extension over a trait.}
Let $R$ be a DVR with fraction field $K$, let $E_K$ be a semistable quiver bundle and suppose $h_Q(E_K)$ extends to $(b_j)_j\in H_Q(R)$. Write $\iota\colon C_K\hookrightarrow C_R$. Choose coherent lattices $F_i\subset\iota_* E_{i,K}$ and put
\[
 F'_j=\sum_{\substack{w\in W\\t(w)=j}}
       \theta_w\big(F_{s(w)}\otimes (L^{\delta(w)})^{-1}\big)
                 \ \subset\ \iota_*E_{j,K}.
\]
Here $\theta_w$ is the composition along $w$, including the twists. The $F'_j$ are coherent since $W$ is finite, and they contain $F_j$ by the paths of length zero. All coefficients of \eqref{eq:paths} extend over $C_R$ by evaluation at the $b_j$. In local frames the formula therefore gives
\[
                   \theta_a(F'_{s(a)})\subset F'_{t(a)}\otimes L_a.
\]
Taking double duals yields a quiver bundle over $C_R$ extending $E_K$. Its invariants equal the prescribed $b_j$ by density.

Apply the elementary modifications in the proof of Corollary~\ref{thm:higgs} to maximal destabilizing subrepresentations, with slope $\mu_\alpha$. Saturating each vertex preserves the arrows, and the possible slopes have bounded denominators. Once these slopes stabilize the induced injections between successive maximal destabilizing terms have eventually equal total rank. They are then isomorphisms, since the vertex ranks agree and equality of shifted slopes forces the total length of the cokernels to vanish. The resulting compatible quotients lie in the closed locus of the product of Quot schemes on which the arrows descend. The same argument over the completed DVR gives a contradiction to generic semistability. Theorem~\ref{thm:criterion} now gives properness over $H_Q$.

Finally, for an acyclic quiver choose integers $n_i$ increasing strictly along every arrow. The one-parameter subgroup $(t^{n_i}1_{V_i})_i$ contracts $V$ to the origin. Thus $A^G=k$, and we may take $H_Q$ to be a point.
\end{proof}

\begin{example}
For $Q=(1\to2)$ the theorem gives a proper adequate moduli space of semistable triples $(E_1,E_2,\theta\colon E_1\to E_2\otimes L)$ for every rational stability parameter, including parameters on walls.

For one vertex with two loops we obtain pairs of twisted endomorphisms without any commutation relation. The individual characteristic polynomials no longer suffice for properness. Indeed, take trivial twists and $E=\OO_C^{\oplus2}$. The family
\[
        \theta_1=\begin{pmatrix}0&1\\0&0\end{pmatrix},
        \qquad
        \theta_2=\begin{pmatrix}0&0\\z&0\end{pmatrix},
        \qquad z\in\A^1
\]
is semistable since $E$ is semistable. Both characteristic polynomials are $T^2$, whereas $\Tr(\theta_1\theta_2)=z$. This invariant descends to the adequate space and maps the fiber of the two individual characteristic polynomials onto $\A^1$. Such a fiber cannot be proper over $k$.
\end{example}

\needspace{13\baselineskip}
\linespread{1.00}\selectfont

\end{document}